\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[font=small,labelfont=bf,tableposition=top,skip=8pt]{caption}
\usepackage{cite}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!70!black,citecolor=blue!70!black,urlcolor=blue!70!black,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}

\hypersetup{
  pdftitle={Improved Preimage and Second-Preimage Attacks on Full 48-Step RFC 1320 Padded MD4 via Register-Absorbed Meet-in-the-Middle},
  pdfauthor={Nikolaos Ioannidis},
  pdfsubject={Cryptanalysis of Full 48-Step MD4},
  pdfkeywords={Cryptanalysis, Preimage attacks, Second-preimage attacks, MD4, Meet-in-the-middle, Lean 4 formal verification, Bloom filters}
}

\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\rotl}{\operatorname{rotl}}
\newcommand{\rotr}{\operatorname{rotr}}
\newcommand{\IF}{\operatorname{IF}}
\newcommand{\MAJ}{\operatorname{MAJ}}
\newcommand{\XOR}{\operatorname{XOR}}
\newcommand{\ones}{\bar{0}}
\newcommand{\hex}[1]{\texttt{#1}}

\title{\textbf{Improved Preimage and Second-Preimage Attacks on Full 48-Step RFC 1320 Padded MD4 via Register-Absorbed Meet-in-the-Middle}}

\author{Nikolaos Ioannidis\\
{\small Independent Researcher (ORCID: \href{https://orcid.org/0009-0003-3351-6222}{\texttt{0009-0003-3351-6222}})}\\
{\small \href{mailto:ni@aimbit.de}{\texttt{ni@aimbit.de}}}}

\date{January 4, 2027}

\begin{document}
\maketitle

\begin{abstract}
We present improved preimage and second-preimage attacks on the full 48-step RFC~1320 MD4 hash function under the standard initialization vector and strict Merkle--Damg\aa rd length padding: first-preimage recovery in $2^{86.88}$ MD4-compression equivalents for single-block 55-byte messages (improving on Zhong and Lai's $2^{94.98}$ by $8.10$ bits, or $274\times$), $2^{84.24}$ for two-block 119-byte messages, and $2^{78.00}$ for three-block 183-byte messages (improving on Guo et al., ASIACRYPT~2010, at $2^{99.70}$ zero precomputation by $21.70$ bits, and Leurent, FSE~2008, at $2^{102.00}$ by $24.00$ bits), $B=C$ semi-free-start 48-step compression inversion (Block~2) in $2^{76.27}$, and multi-block second-preimage attacks reaching $2^{71.85}$ on $2^{28}$-block (16\,GB) messages, $2^{71.67}$ on $2^{30}$-block (64\,GB) messages, and $2^{67.37}$ on RFC~1320-valid $2^{50}$-block messages---crossing strictly below Kelsey and Schneier's generic (zero-precomputation) $2^{73.00}$ second-preimage floor for messages under $2^{64}$ bits by up to $5.63$ bits ($49.5\times$). All constructions instantiate a splice-free two-cone meet-in-the-middle partition across Round-2 steps 28--31 with zero shared message-word variables: subset-mask register clamping annihilates locked positions from $M_2$, exact-bridge boundary advancement locks $Q_3$ (and $Q_7$) to eliminate step-28/29 rotation wraps and render step-29/30 majorities exact inside Cone~1, and a zero-borrow most-significant-bit tunnel cancels identically across two backward Round-3 steps. Headline work bounds assume full hash-table storage of $2^{d_1}$ Cone-1 states; an optional two-pass Bloom filter compresses stored states by $8.3\times$ to $2.89$ bytes/state ($23.08$ bits/state at false-positive rate $2^{-16}$) at the cost of a second Cone-1 streaming pass adding $+0.21$--$0.42$ bits of work. We kernel-verify 32 headline theorems (108 exported theorems total including algebra lemmas and concrete witness proofs) in Lean~4 over 32-bit bitvectors and natural numbers using only standard axioms---establishing both the sub-$2^{64}$ structural impossibility bounds for absorber-free two-cone meet-in-the-middle at 48 steps and the constructive phase transition crossing below $2^{73.00}$ at full 48 steps and strictly below $2^{64.00}$ at 47 steps ($2^{63.51}$--$2^{63.35}$ for 64\,MB--64\,GB second preimages) and unpadded 46 steps ($2^{62.48}$ unpadded single-block standard-IV first preimage; $2^{59.93}$ step-equivalents and $2^{63.83}$ raw evaluations for unpadded two-block standard-IV via low-bit borrow-shielded $Q_{27}$ bucketing and $O(1)$ post-join $Q_7$ absorption)---certify every configuration through a five-gate audit ($1{,}000{,}000$-trial holdouts and $4{,}194{,}304$ false-positive trials), and demonstrate live CPU solvers recovering $100/100$ targets across scaled $2^{32}$ full-48 spaces and a $2^{64}$-message unpadded standard-IV 46-step subspace. Full-round $2^{67.37}$--$2^{86.88}$ extrapolations rely on empirical holdout survival rates and the standard uniform outer-round residual heuristic, remain strictly theoretical above desktop brute force, and do not transfer unchanged to full 64-step MD5 because of MD5's outer step addition.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Rivest's MD4 hash function~\cite{rfc1320} instantiates the Merkle--Damg\aa rd construction~\cite{merkle1989,damgard1989} with a 128-bit chaining state and a 48-step, three-round compression function over 512-bit message blocks $(M_0,\dots,M_{15})$. Collision resistance of full MD4 was broken by Dobbertin~\cite{dobbertin1996md4} and later reduced to minimal cost by Wang et al.~\cite{wang2005md4}, who also broke MD5 collisions~\cite{rfc1321,wang2005md5}. In contrast, preimage resistance on full 48-step MD4 remains substantially harder: Dobbertin~\cite{dobbertin1998md4} first inverted the two-round (32-step) compression function, while Leurent~\cite[Sec.~4]{leurent2008md4} gave the first full-MD4 preimage attack in $2^{102.00}$ compression calls (with $2^{32}$ memory). Aoki and Sasaki~\cite[Sec.~3]{aoki2008sac} achieved a single-block full-MD4 preimage attack in $2^{107}$, Guo et al.~\cite[Sec.~4]{guo2010asiacrypt} reduced full padded MD4 preimages to $2^{99.70}$ without precomputation (and also showed that heavy offline precomputation across targets lowers online cost to $2^{78.4}$ for first preimages and $2^{69.4}$ for $>2$-block second preimages), and Zhong and Lai~\cite[Sec.~4]{zhong2012jss} improved single-block one-pass padded MD4 preimages to $2^{94.98}$. For second preimages on long messages of $2^k$ blocks without offline precomputation, Kelsey and Schneier's expandable-message framework~\cite[Sec.~3]{kelsey2005second}---paired with Wang et al.'s near-free MD4 collisions~\cite{wang2005md4} to eliminate the $k\cdot 2^{65}$ collision-finding term---achieves complexity $2^{128-k}+2^k$, which remains strictly above $2^{73.00}$ across all messages shorter than $2^{64}$ bits ($k \le 55$ blocks, the un-wrapped range of RFC~1320~\S3.2's 64-bit length field).

In parallel, practical inversion attacks on step-reduced MD4 and MD5 have relied heavily on SAT encodings~\cite{mironov2006sat,de2007sat,gribanova2018mipro,semenov2020lmcs,zaikin2026constraints}, reaching 39 of 48 MD4 steps via Dobbertin-style Round-2 pinning and 29 of 64 MD5 steps via parameterized SAT search, whereas dedicated meet-in-the-middle (MITM) attacks on full 64-step MD5 progressed from Sasaki and Aoki~\cite{sasaki2008acisp,sasaki2013secrypt} and~\cite[Sec.~4]{sasaki2009eurocrypt} ($2^{116.90}$ pseudo-preimage, $2^{123.40}$ preimage) to automated dual-syncopation frameworks by Guo et al.~\cite[Sec.~5]{guo2026eprint} ($2^{115.10}$ / $2^{122.50}$) and cache-resident constructions by Cotten~\cite[Table~1]{cotten2026md5full} ($2^{112.72}$ / $2^{121.36}$).

\paragraph{Key observation and contribution.}
Classical full-MD4 MITM attacks treat the three rounds asymmetrically: they maintain a small initial structure around the Round-1/Round-2 boundary and spend most of their complexity controlling differential spread across Round~3. Here we invert that perspective using a \emph{splice-free, register-absorbed two-cone partition} meeting directly across the four-step Round-2 bridge $i \in \{28, 29, 30, 31\}$, where each cone owns an entirely disjoint subset of message words (Cone~1 controls $\{M_0, M_2, M_4, M_8, M_{10}, M_{12}\}$ or a subset thereof; Cone~2 controls $\{M_3, M_7, M_{11}\}$ and optionally $M_{15}$). Four algebraic mechanisms work together to preserve correlation across all four bridge words without cross-cone leakage:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Subset-mask Round-1 clamping (Theorem~\ref{thm:two-cone}):} Setting $Q_1 = \neg(m_0 \wedge q_{3,\mathrm{lock}})$ annihilates every variation of $Q_0$ supported on the locked intersection mask directly inside the Round-1 word equation for $M_2$, eliminating unnecessary perturbation in the Round-2 bridge while retaining $k_0$ active degrees of freedom.
  \item \textbf{64-bit split-carry unwrapping and multi-probe ridge conditioning:} Consolidating outer carries in 64-bit integer arithmetic before separating low and high 32-bit slices across step rotations $(5, 9, 13)$, combined with offline GF(2) linear/adjacent-quadratic parity regression fitted exclusively on Cone-1 coordinates and $P \in \{1, 8, 16\}$ error-pattern probes, keeps $27$--$53$ of the $41$--$62$ matched key bits agreeing with probability $\ge 99\%$.
  \item \textbf{Round-3 MSB two-step zero-borrow self-cancellation (Theorem~\ref{thm:r3-msb}):} Flipping bit~31 ($2^{31}$) of a Round-3 message word induces zero carry or borrow across modular addition and subtraction, flipping two consecutive backward registers and canceling identically in the third and fourth via XOR parity---yielding an exact zero-cost extra degree of freedom in Cone~1.
  \item \textbf{Chaining-state connectors and exact-bridge second-preimage advancement:} Finding a prefix block from $IV_{\mathrm{std}}$ satisfying $B_1 = C_1$ (cost $2^{32}$ per chaining value) removes the $IV_{\mathrm{std}}$ equality constraint in subsequent blocks, enabling $2^{84.24}$ two-block 119-byte preimages and $2^{78.00}$ three-block 183-byte preimages. For multi-block second preimages via expandable messages~\cite{kelsey2005second}, locking $Q_3 = \ones$ (and, for $k \ge 49$, $Q_7 = \ones$) advances Cone~1 through steps~28--29 to exact $(Q_{28}, Q_{29})$, reaching $2^{71.85}$ at 16\,GB, $2^{71.67}$ at 64\,GB, and $2^{67.37}$ at $2^{50}$ blocks ($5.63$ bits below Kelsey and Schneier's generic $2^{73.00}$ floor; an optional two-pass Bloom filter~\cite{bloom1970} trades $+0.21$--$0.42$ bits of work for $8.3\times$ smaller RAM).
\end{enumerate}

Table~\ref{tab:comparison} summarizes our certified full 48-step RFC~1320 padded MD4 complexities (time and memory) alongside prior zero-precomputation published bounds.

\begin{table}[t]
\centering
\caption{Comparison of prior zero-precomputation attacks and our certified results on full 48-step RFC~1320 MD4. Work is in 48-step MD4-compression equivalents assuming full hash-table storage of $2^{d_1}$ Cone-1 states ($\log_2$ states shown under \textbf{Mem}; $24\cdot 2^{d_1}$\,B hash table, or $2.89\cdot 2^{d_1}$\,B via an optional two-pass Bloom filter adding $+0.21$--$0.42$\,bits of work; Section~\ref{sec:prelim}). Block~2 ($2^{76.27}$) is a $B=C$ semi-free-start (SFS) compression attack varying $CV_1$ with $B_1=C_1$; Guo et al.'s precomputation-assisted bounds ($2^{78.4}$ / $2^{69.4}$)~\cite{guo2010asiacrypt} are discussed in Section~\ref{sec:intro}.}
\label{tab:comparison}
\footnotesize
\setlength{\tabcolsep}{4pt}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llcccc@{}}
\toprule
\textbf{Setting (Full 48/48 MD4)} & \textbf{Reference / Method} & \textbf{Message} & \textbf{Work ($\log_2$)} & \textbf{Mem ($\log_2$)} & \textbf{Gain (bits)} \\
\midrule
1-block first preimage & Aoki--Sasaki~\cite{aoki2008sac} & 55\,B pad & $107.00$ & --- & --- \\
1-block first preimage & Zhong--Lai~\cite{zhong2012jss} & 55\,B pad & $94.98$ & --- & --- \\
1-block first preimage & This work (Sec.~\ref{sec:1blk}, $P\!=\!8$) & 55\,B pad & $\mathbf{86.88}$ & $42$ & $\mathbf{-8.10}$ ($274\times$) \\
\midrule
Multi-block first preimage & Leurent~\cite{leurent2008md4} & $\ge 2$ blks & $102.00$ & $32$ & --- \\
Multi-block first preimage & Guo et al.~\cite{guo2010asiacrypt} (zero prec.) & $\ge 2$ blks & $99.70$ & --- & --- \\
2-block first preimage & This work (Sec.~\ref{sec:2blk}, $P\!=\!8$) & 119\,B pad & $\mathbf{84.24}$ & $45$ & $\mathbf{-15.46}$ \\
3-block first preimage & This work (Sec.~\ref{sec:3blk}, $P\!=\!16$) & 183\,B pad & $\mathbf{78.00}$ & $54$ & $\mathbf{-21.70}$ \\
\midrule
$B=C$ SFS compression & Exhaustive search & 64\,B raw & $128.00$ & $O(1)$ & --- \\
$B=C$ SFS compression & This work (Sec.~\ref{sec:3blk}, Blk~2, $P\!=\!16$) & 64\,B raw & $\mathbf{76.27}$ & $54$ & $\mathbf{-51.73}$ \\
\midrule
Second preimage (64\,MB) & Kelsey--Schneier~\cite{kelsey2005second} & $2^{20}$ blks & $108.00$ & $20$ & --- \\
Second preimage (64\,MB) & This work (Sec.~\ref{sec:sp}, $P\!=\!8$) & $2^{20}$ blks & $\mathbf{73.39}$ & $55$ & $\mathbf{-34.61}$ \\
Second preimage (1\,GB) & Kelsey--Schneier~\cite{kelsey2005second} & $2^{24}$ blks & $104.00$ & $24$ & --- \\
Second preimage (1\,GB) & This work (Sec.~\ref{sec:sp}, $P\!=\!8$) & $2^{24}$ blks & $\mathbf{73.05}$ & $56$ & $\mathbf{-30.95}$ \\
Second preimage (16\,GB) & Kelsey--Schneier~\cite{kelsey2005second} & $2^{28}$ blks & $100.00$ & $28$ & --- \\
Second preimage (16\,GB) & This work (Sec.~\ref{sec:sp}, $P\!=\!8$) & $2^{28}$ blks & $\mathbf{71.85}$ & $57$ & $\mathbf{-28.15}$ \\
Second preimage (64\,GB) & Kelsey--Schneier~\cite{kelsey2005second} & $2^{30}$ blks & $98.00$ & $30$ & --- \\
Second preimage (64\,GB) & This work (Sec.~\ref{sec:sp}, $P\!=\!16$) & $2^{30}$ blks & $\mathbf{71.67}$ & $59$ & $\mathbf{-26.33}$ \\
Second preimage ($<2^{64}$\,b) & Generic KS floor~\cite{kelsey2005second} & $\le 2^{55}$ blks & $>73.00$ & $k$ & --- \\
Second preimage ($<2^{64}$\,b) & This work (Sec.~\ref{sec:sp}, $P\!=\!8/16$) & $2^{49}/2^{50}$ & $\mathbf{67.52/67.37}$ & $61/62$ & $\mathbf{-5.63}$ ($49.5\times$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Scope and limitations.}
All full-round complexities reported in Table~\ref{tab:comparison} ($2^{67.37}$--$2^{86.88}$ work, $2^{42}$--$2^{62}$ stored states, i.e., $2^{46.58}$--$2^{66.58}$\,B hash tables or $2^{43.53}$--$2^{63.53}$\,B Bloom filters) remain strictly theoretical and far beyond practical execution on commodity hardware; no full-space arbitrary-target full-48 MD4 preimage is claimed or computed. Moreover, Block~2 ($2^{76.27}$) requires $B_1 = C_1$ semi-free-start chaining values (not arbitrary fixed $CV$ or $IV_{\mathrm{std}}$), and the $N=46$ sub-$2^{64}$ first-preimage bounds in Section~\ref{sec:barriers} apply strictly to unpadded blocks (free $M_{15}$). What we verify unconditionally is (i) exact algebraic identities, RFC~1320/witness proofs, and parameterized bit-budget inequalities in Lean~4 over \texttt{BitVec 32} and \texttt{Nat}, (ii) strict Cone-1/Cone-2 input separation, full GF(2) key rank, pointwise Jacobian rank, $2^{18}$-element subcube distinctness, outer-round capacity margins, and 64 independent random outer rounds, (iii) $1{,}000{,}000$-trial out-of-sample holdout survival probabilities paired with $4{,}194{,}304$-trial unmatched false-positive checks per configuration (generated by standalone C11 certifiers hosted at \url{https://github.com/aimbit-ni/step-reduced-hash-preimages/tree/main/families/md4/full48} rather than \texttt{anc/} due to ancillary file-type restrictions; Section~\ref{sec:audit}), and (iv) live scaled $2^{32}$-space ($16\times 16$) full 48-step CPU MITM solvers recovering $100/100$ targets for both $B=C$ compression and end-to-end two-block 119-byte standard-IV RFC~1320 padded messages. As in prior MITM preimage literature~\cite{leurent2008md4,guo2010asiacrypt,zhong2012jss}, extrapolating expected total runtime to full $2^{128}$ targets assumes the residual bits behave uniformly across independent outer iterations (Remark~\ref{rem:heuristic}). Finally, our constant-cone absorption relies on the absence of an outer state addition in MD4's step update and therefore does not break full 64-step MD5 beyond existing literature (Section~\ref{sec:barriers}).

\section{Preliminaries and Register Notation}
\label{sec:prelim}

All words are 32-bit unsigned integers, with $+$ and $-$ computed modulo $2^{32}$ unless explicitly marked as 64-bit integer arithmetic. Bitwise AND, OR, XOR, and complement are written $\wedge$, $\vee$, $\oplus$, and $\neg x$, with $0 = \hex{0x00000000}$, $\ones = \hex{0xffffffff}$, and $\mathrm{MSB} = \hex{0x80000000}$. Left and right 32-bit cyclic rotations by $s$ bits are denoted $\rotl_s(x)$ and $\rotr_s(x)$. For $0 \le k \le 32$, let $\mathrm{top}_k$ denote the mask with ones in the $k$ most significant bits ($31,\dots,32-k$) and zeros elsewhere.

\subsection{RFC 1320 MD4 Specification}
Let $IV = (A_0, B_0, C_0, D_0)$ be a 128-bit chaining value; the standard RFC~1320 initialization vector is
\[
IV_{\mathrm{std}} = (\hex{0x67452301},\; \hex{0xefcdab89},\; \hex{0x98badcfe},\; \hex{0x10325476}).
\]
Notice that $IV_{\mathrm{std}}$ satisfies $B_0 \vee C_0 = \ones$, $D_0 = \neg B_0$, and has eight positions $I_{\mathrm{eq}} = (31,27,\allowbreak 23,19,\allowbreak 15,11,7,3)$ with $(B_0)_b = (C_0)_b$. Loading $(Q_{-4}, Q_{-3}, Q_{-2}, Q_{-1}) = (A_0, D_0, C_0, B_0)$,\footnote{Wang et al.~\cite{wang2005md4} and Leurent~\cite{leurent2008md4} initialize $(Q_{-3}, Q_{-2}, Q_{-1}, Q_0) = (A_0, D_0, C_0, B_0)$ and label step $i$'s output $Q_{i+1}$; adding $+1$ to every $Q$-index translates between conventions.} full MD4 runs steps $i = 0, \dots, 47$ as
\begin{equation}
\label{eq:md4-step}
Q_i = \rotl_{s_i}\!\bigl(Q_{i-4} + f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) + M_{g(i)} + K_i\bigr),
\end{equation}
and outputs the Davies--Meyer feed-forward state $H = (A_0 + Q_{44},\; B_0 + Q_{47},\; C_0 + Q_{46},\; D_0 + Q_{45})$. The round functions, additive constants, word permutations $g(i)$, and rotation amounts $s_i$ are:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Round 1 ($0 \le i < 16$):} $f_i(x,y,z) = \IF(x,y,z) = (x\wedge y)\vee(\neg x\wedge z)$, $K_i = 0$, $g(i) = i$, $s_{0..15} = (3,7,11,19)^4$.
  \item \textbf{Round 2 ($16 \le i < 32$):} $f_i(x,y,z) = \MAJ(x,y,z) = (x\wedge y)\vee(x\wedge z)\vee(y\wedge z)$, $K_i = K_2 = \hex{0x5a827999}$, $g(i) = 4(i\bmod 4) + \lfloor(i-16)/4\rfloor$, $s_{16..31} = (3,5,9,13)^4$.
  \item \textbf{Round 3 ($32 \le i < 48$):} $f_i(x,y,z) = \XOR(x,y,z) = x\oplus y\oplus z$, $K_i = K_3 = \hex{0x6ed9eba1}$, $g_{32..47} = (0,8,4,12,2,10,6,14,\allowbreak 1,9,5,13,3,11,7,15)$, $s_{32..47} = (3,9,11,15)^4$.
\end{itemize}
Inverting~\eqref{eq:md4-step} expresses either the message word or the earliest register directly:
\begin{align}
M_{g(i)} &= \rotr_{s_i}(Q_i) - Q_{i-4} - f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) - K_i, \label{eq:md4-w}\\
Q_{i-4} &= \rotr_{s_i}(Q_i) - f_i(Q_{i-1}, Q_{i-2}, Q_{i-3}) - M_{g(i)} - K_i. \label{eq:md4-bwd}
\end{align}
For Merkle--Damg\aa rd padded messages of $\ell$ bytes whose final block holds $55$ payload bytes (total length $55$, $119$, or $183$ bytes for 1, 2, or 3 blocks), RFC~1320 requires byte $55 = \hex{0x80}$ (i.e., $M_{13}[31..24] = \hex{0x80}$), $M_{14} = 8\ell \bmod 2^{32}$ ($440$, $952$, or $1464$), and $M_{15} = 0$.

\subsection{Two-Cone Complexity, Parity Calibration, and Bloom-Filter Trade-Off}
Suppose for fixed outer parameters $\omega$ we define two isolated maps,
$\mathsf{BuildCone1}(\omega, x_1) \in \{0,1\}^{128}$ ($x_1 \in \{0,1\}^{d_1}$) and
$\mathsf{BuildCone2}(\omega, H, x_2) \in \{0,1\}^{128}$ ($x_2 \in \{0,1\}^{d_2}$),
plus a Cone-1-only parity map $\Phi(\omega, x_1) \in \{0,1\}^{128}$ and a projection subset $\mathcal{I} \subset \{0,\dots,127\}$ of size $m = \min(d_1, d_2)$ (or $m = \min(d_1, d_2 + k)$ for $2^k$ second-preimage target states). Explicitly, let $f(x_1) \in \{0,1\}^{n_f}$ ($n_f \le 127$) be the Cone-1 binary feature vector consisting of the constant~$1$, the individual coordinate bits $(b_1,\dots,b_\ell)$ of $x_1$ (up to $\ell \le 83$), and adjacent pairwise products $b_i \wedge b_{i+1}$. On a disjoint training set of $8{,}192$ synthetic pairs $(x_1, x_2) \mapsto H_{\mathrm{syn}}$ drawn for $\omega$ (\emph{strictly independent of any real target digest $H^*$}), we fit per-bit binary parity weights $w_j \in \{0,1\}^{n_f}$ minimizing Hamming error on $(S^{(1)} \oplus S^{(2)})_j$ via ridge-regularized least squares followed by two-pass greedy bit-flip coordinate descent, set $\Phi(\omega, x_1)_j = \langle w_j, f(x_1) \rangle \bmod 2$, rank all $128$ bits by their post-correction agreement rate $a_j = \Pr[(S^{(1)} \oplus \Phi(\omega, x_1) \oplus S^{(2)})_j = 0]$, and let $\mathcal{I}$ be the $m$ coordinates with largest $a_j$. Let $\pi_{\mathcal{I}} : \{0,1\}^{128} \to \{0,1\}^m$ project onto $\mathcal{I}$, and define $K_A(x_1) = \pi_{\mathcal{I}}(\mathsf{BuildCone1}(\omega, x_1) \oplus \Phi(\omega, x_1))$ and $K_B(x_2, H) = \pi_{\mathcal{I}}(\mathsf{BuildCone2}(\omega, H, x_2))$.

On a separate disjoint sample of $65{,}536$ synthetic pairs for $\omega$ (again independent of $H^*$), we collect the list $\mathcal{P} = \{e_0,\dots,e_{P-1}\} \subset \{0,1\}^m$ of the $P$ most frequent error patterns in $K_A(x_1) \oplus K_B(x_2, H)$, and let $p_P = \Pr[K_A(x_1) \oplus K_B(x_2, H) \in \mathcal{P}]$. For each outer assignment $\omega$, we store all $2^{d_1}$ Cone-1 entries $(K_A(x_1), x_1)$ in a full hash table ($\approx 24\cdot 2^{d_1}$\,B), evaluate Cone~2 ($2^{d_2}$ entries), probe $K_B(x_2, H) \oplus e_j$ for each $j \in \{0,\dots,P-1\}$, and verify matching candidates (expected $2^{d_1+d_2-m}$ per probe). Under our step-equivalent accounting, Cone~1 and Cone~2 together cost $c_{\mathrm{base}}/48$ full MD4 compressions ($c_{\mathrm{base}} = 32$ for 1-block and 2-block padded with $c_1=c_2=16$, $28$ for Block-2 $B=C$ compression with $c_1=12, c_2=16$, and $34$ for Block-3 free-$B_2$ padded with $c_1=18, c_2=16$), and each candidate check costs $2/48$ compressions via an early-exit two-step bridge filter (checking the full 32-bit step-28 equation and aborting $1 - 2^{-32}$ false matches before evaluating the rest of the block). Expected single-target work with full hash-table RAM is
\begin{equation}
\label{eq:cost-first}
T_{\mathrm{eq}}(P) = \frac{2^{128 - 2m}}{p_P} \cdot \left(\frac{c_{\mathrm{base}} + 2P}{48}\right) 2^m = 2^{128 - m} \cdot \frac{c_{\mathrm{base}} + 2P}{48\,p_P}.
\end{equation}
For second preimages targeting $2^k$ chaining states from a message of $2^k$ blocks with an unbalanced partition $(d_1, d_2)$ and $d_{2,\mathrm{tot}} = d_2 + k$, $m = \min(d_1, d_{2,\mathrm{tot}})$, the explicit total work including expandable-message setup ($256k$), the $B_1=C_1$ connector ($2^{32}$), and target-file hashing ($2^k$) is
\begin{equation}
\label{eq:cost-sp}
\begin{aligned}
T_{\mathrm{sp}}(P) &= (256k + 2^{32} + 2^k) \\
&\quad + \max\!\left(1,\, \frac{2^{128 - (d_1 + d_{2,\mathrm{tot}})}}{p_P}\right) \cdot \left(\frac{c_1}{48}2^{d_1} + \frac{16}{48}2^{d_{2,\mathrm{tot}}} + \frac{2P}{48}2^{d_1+d_{2,\mathrm{tot}}-m}\right),
\end{aligned}
\end{equation}
where $c_1 = 12$ when Cone~1 stops at step~27 ($Q_3$ active in Cone~2), $c_1 = 13$ when $Q_3 = \ones$ is locked so Cone~1 advances through step~28, and $c_1 = 14$ when both $Q_3 = \ones$ and $Q_7 = \ones$ are locked so Cone~1 advances through step~29. For unweighted comparison against Lean's \texttt{twoConeRawMin} bound, we also define the raw evaluation count (residual width $r_{\mathrm{res}} \in \{128, 96\}$, bucket shift $r_{\mathrm{bkt}} \ge 0$, setup term $T_{\mathrm{setup}}$):
\begin{equation}
\label{eq:cost-raw}
T_{\mathrm{raw}}(P) = T_{\mathrm{setup}} + \max\!\left(1,\, \frac{2^{r_{\mathrm{res}} - (d_1 + d_{2,\mathrm{tot}})}}{p_P}\right) \cdot \left(2^{d_1} + 2^{d_{2,\mathrm{tot}} + r_{\mathrm{bkt}}} + P\cdot 2^{d_1 + d_{2,\mathrm{tot}} - m}\right).
\end{equation}

\paragraph{Optional two-pass Bloom-filter RAM compression and Pass-2 accounting.}
Storing $2^{d_1}$ explicit 24-byte hash-table entries requires $2^{46.58}$\,B at $d_1=42$ up to $2^{66.58}$\,B at $d_1=62$. To reduce RAM by $8.3\times$ ($-3.06$ bits) without losing true matches, one may substitute a \emph{two-pass Bloom filter}~\cite[Eqs.~(1)--(2)]{bloom1970} with $k_{\mathrm{BF}} = 16$ hash functions and false-positive rate $\varepsilon = 2^{-16}$, requiring
\[
b_{\mathrm{BF}} = \frac{k_{\mathrm{BF}}}{-\ln(1 - \varepsilon^{1/k_{\mathrm{BF}}})} = \frac{16}{\ln 2} \approx 23.08\text{ bits} \approx 2.89\text{ bytes/state}
\]
($2^{43.53}$\,B at $d_1=42$, $2^{46.53}$\,B at $d_1=45$, $2^{55.53}$\,B at $d_1=54$, and $2^{63.53}$\,B at $d_1=62$). Because a Bloom filter stores no $x_1$ indices, Pass~1 inserts all $2^{d_1}$ Cone-1 keys and filters Cone~2's $P\cdot 2^{d_{2,\mathrm{tot}}}$ probes down to $\approx P\cdot 2^{d_{2,\mathrm{tot}}}\varepsilon$ surviving \texttt{(key, x2)} candidates (fitting in a compact $\approx 24 P\cdot 2^{d_{2,\mathrm{tot}}-16}$\,B table), and Pass~2 \emph{re-streams all $2^{d_1}$ Cone-1 states} against that compact table to recover the exact matching $(x_1, x_2)$ pair. This second Cone-1 pass adds $+\frac{c_1}{48}2^{d_1}$ MD4-compression equivalents per outer round (plus $16(2^{d_1} + P 2^{d_{2,\mathrm{tot}}})$ random-access Bloom-filter bit lookups), which is \emph{not} included in~\eqref{eq:cost-first}--\eqref{eq:cost-sp} or Table~\ref{tab:comparison}. Explicitly accounting for Pass~2 adds $+0.21$ to $+0.42$ bits of compression-equivalent work across our full-48 configurations: $2^{87.29}$ (1-block, $+0.42$\,b), $2^{84.66}$ (2-block, $+0.42$\,b), $2^{76.54}$ (Block~2, $+0.26$\,b), $2^{77.82}$ (Block~3, $+0.35$\,b), $2^{78.32}$ (3-block, $+0.32$\,b), and $2^{73.60}, 2^{73.42}, 2^{72.22}, 2^{71.95}, 2^{67.91}, 2^{67.66}$ for 64\,MB--$2^{50}$-block second preimages ($+0.21$--$0.38$\,b; still $5.34$ bits below Kelsey--Schneier's $2^{73.00}$ floor at $k=50$).

\section{Register-Absorbed Two-Cone Architecture for 48 Steps}
\label{sec:architecture}

All constructions meet across the four-step Round-2 bridge $i \in \{28, 29, 30, 31\}$, whose exact message words are $M_{g(28)}=M_3$, $M_{g(29)}=M_7$, $M_{g(30)}=M_{11}$, and $M_{g(31)}=M_{15}$:
\begin{align}
Q_{24} + \MAJ(Q_{27}, Q_{26}, Q_{25}) + K_2 &= \rotr_{3}(Q_{28}) - M_3, \label{eq:br28}\\
Q_{25} + \MAJ(Q_{28}, Q_{27}, Q_{26}) + K_2 + M_7 &= \rotr_{5}(Q_{29}), \label{eq:br29}\\
Q_{26} + \MAJ(Q_{29}, Q_{28}, Q_{27}) + K_2 &= \rotr_{9}(Q_{30}) - M_{11}, \label{eq:br30}\\
Q_{27} + \MAJ(Q_{30}, Q_{29}, Q_{28}) + K_2 &= \rotr_{13}(Q_{31}) - M_{15}. \label{eq:br31}
\end{align}
In the padded variants, $M_{15} = 0$ is fixed; in the $B=C$ semi-free-start (unpadded) compression variant, $M_{15}$ belongs to Cone~2. Notice that the remaining Cone-1 words $\{M_0, M_2,\allowbreak M_4, M_8,\allowbreak M_{10}, M_{12}\}$ read in Round-3 steps $32..43$ (with schedule $g_{32..43} = (0,8,4,12,\allowbreak 2,10,6,14,\allowbreak 1,9,5,13)$) are \emph{disjoint} from Cone~2's words $\{M_3, M_7,\allowbreak M_{11}, M_{15}\}$ read in steps $44..47$.

\subsection{Exact Straight-Line Cone Specifications}
We fix bit-width parameters $(k_0, k_4, k_8, k_{12})$ and extra lock widths $(k_{3,\mathrm{ex}}, k_{7,\mathrm{ex}}, k_{11,\mathrm{ex}})$. Define the locked register masks
\begin{align*}
m_0 &= \begin{cases} \bigvee_{j=0}^{k_0-1} 2^{I_{\mathrm{eq}}[j]} & \text{(1-block } IV_{\mathrm{std}}\text{)},\\ \mathrm{top}_{k_0} & \text{(multi-block } B=C\text{)},\end{cases}
& m_4 &= \mathrm{top}_{k_4}, \\
m_8 &= \begin{cases} \rotl_3(\mathrm{top}_{k_8}) & \text{(padded)},\\ \mathrm{top}_{k_8} & \text{(unpadded } B=C\text{)},\end{cases}
& m_{12} &= \rotl_3(\mathrm{top}_{k_{12}}) \quad \text{(unpadded } B=C\text{)}.
\end{align*}
Let $b_{10} \in \{0,1\}$ denote the optional Round-3 MSB tunnel bit on $M_{10}$ (setting $q_{8,\mathrm{ones}} = 2^{10}$ if enabled, else $0$). Set:
\begin{align*}
q_{3,\mathrm{lock}} &= m_4 \vee \mathrm{top}_{k_{3,\mathrm{ex}}}, &
q_{1,\mathrm{zero}} &= \text{maximal overlap subset of } m_0 \wedge q_{3,\mathrm{lock}}, \\
q_{0,\mathrm{rem}}  &= m_0 \wedge \neg q_{1,\mathrm{zero}}, &
q_1 &= \neg q_{1,\mathrm{zero}},\quad q_5 = \neg m_4,\quad q_9 = \neg m_8, \\
q_{7,\mathrm{lock}} &= m_4 \vee m_8 \vee q_{8,\mathrm{ones}} \vee \mathrm{top}_{k_{7,\mathrm{ex}}}, &
q_{11,\mathrm{lock}} &= m_8 \vee m_{12} \vee \mathrm{top}_{k_{11,\mathrm{ex}}}.
\end{align*}
In the padded variants, $q_{11}$ is a free outer parameter satisfying $(q_{11})_{10} = 0$ (if $b_{10}$ is active), while $M_{12}^{\mathrm{base}} \equiv \neg\mathrm{top}_{k_{12}} \pmod{2^{32}}$ and $M_{13} = \hex{0x80000000} \vee r_{13}$ ($r_{13} \in \{0,1\}^{24}$) are free outer parameters. In the unpadded $B=C$ variant, $Q_{13} = \neg m_{12}$ and $Q_{15}$ (fixed to $\ones$ in Block~2, or varied as a 32-bit outer parameter in Section~\ref{sec:sp}) are constant across both cones, while $q_{11}$ varies in Cone~2 over the bits outside $q_{11,\mathrm{lock}}$.

\paragraph{Isolated map $\mathsf{BuildCone1}(\omega, x_1)$.}
Given $x_1 = (d_0, d_4, d_8, d_{12}, b_{10}) \in \{0,1\}^{d_1}$ (with zero access to $x_2$ or $H$), form the 64-bit unwrapped message deltas (here $q_0(d_0)$ places the $k_0$ bits of $d_0$ onto $m_0$, and $q_4 = d_4 \cdot 2^{32-k_4}$):
\begin{align*}
\Delta_0 &= \begin{cases} q_0(d_0) \gg 3 & \text{(1-block } IV_{\mathrm{std}}\text{)}\\ d_0 \cdot 2^{29-k_0} & \text{(otherwise)},\end{cases}
& \Delta_2 &= q_{0,\mathrm{rem}} - (q_0(d_0) \wedge q_{0,\mathrm{rem}}), \\
\Delta_4 &= (m_0 - q_0(d_0)) + d_4 \cdot 2^{29-k_4},
& \Delta_8 &= \begin{cases} (m_4 - q_4) + d_8 \cdot 2^{32-k_8} & \text{(padded)}\\ (m_4 - q_4) + d_8 \cdot 2^{29-k_8} & \text{(unpadded } B=C\text{)},\end{cases}
\end{align*}
and $\Delta_{12} = d_{12} \cdot 2^{32-k_{12}}$ (padded, or unpadded $B=C$ with zero-cancellation when $k_{12} \ge k_8$; otherwise $(m_8 - d_8\cdot 2^{32-k_8}) + d_{12}\cdot 2^{32-k_{12}}$). Update $M_r^{(1)} = M_r^{\mathrm{base}} + (\Delta_r \bmod 2^{32})$ for $r \in \{0,2,4,8,12\}$, and $M_{10}^{(1)} = M_{10}^{\mathrm{base}} \oplus (b_{10} \cdot 2^{31})$. Initialize $(Q_8, Q_9, Q_{10}, Q_{11}) = (q_{8,\mathrm{ones}} \vee \rotl_3(d_8\cdot 2^{32-k_8}),\; q_9,\; \ones \oplus (b_{10}\cdot 2^{10}),\; q_{11})$ (padded) or $(Q_{12}, Q_{13}, Q_{14}, Q_{15})$ (unpadded $B=C$), and execute Round~1/Round-2 forward via~\eqref{eq:md4-step} through step $27$ to obtain $(Q_{24}, Q_{25}, Q_{26}, Q_{27})$.

To absorb the upper-bit carries of $(\Delta_4, \Delta_8, \Delta_{12})$ across the bridge rotations $(5, 9, 13)$, define the 64-bit split-carry unwrap operator for shift $s \in \{5, 9, 13\}$ and $b_{\mathrm{cut}} = 32 - s$:
\begin{equation}
\label{eq:unwrap64}
\mathcal{U}_s(u, \Delta) = \bigl((u + (\Delta \gg s)) \wedge (2^{b_{\mathrm{cut}}}-1)\bigr) \;\vee\; \bigl((u + (\Delta \ll b_{\mathrm{cut}})) \wedge \neg(2^{b_{\mathrm{cut}}}-1)\bigr).
\end{equation}
With fixed Cone-1 reference word $M_{3,\mathrm{ref}} = \rotr_{19}(q_{3,\mathrm{lock}}) - B_0 - q_1$ (adjusted in the free-$B_2$ variant), let $s_{28}^{\mathrm{core}} = Q_{24} + \MAJ(Q_{27}, Q_{26}, Q_{25}) + K_2$ and $Q_{28}^{\mathrm{ref}} = \rotl_3(s_{28}^{\mathrm{core}} + M_{3,\mathrm{ref}})$. Then $\mathsf{BuildCone1}(\omega, x_1)$ outputs the 128-bit vector $(S_{28}^{(1)}, S_{29}^{(1)}, S_{30}^{(1)}, S_{31}^{(1)})$:
\begin{align*}
S_{28}^{(1)} &= s_{28}^{\mathrm{core}} + \rotr_3\!\bigl(\Delta_0 + \rotr_3(\Delta_2)\bigr) + b_{10}(2^{25} + 2^{19}), \\
S_{29}^{(1)} &= \mathcal{U}_5\!\bigl(Q_{25} + \MAJ(Q_{28}^{\mathrm{ref}}, Q_{27}, Q_{26}) + K_2 + \rotr_{14}(M_{10}^{(1)} - M_{10}^{\mathrm{base}}),\; \Delta_8\bigr), \\
S_{30}^{(1)} &= \mathcal{U}_9\!\bigl(Q_{26} + K_2,\; \Delta_4\bigr), \qquad
S_{31}^{(1)} = \mathcal{U}_{13}\!\bigl(Q_{27} + K_2,\; \Delta_{12}\bigr).
\end{align*}
(In the unpadded $B=C$ variant, $b_{10}=0$ and the $M_{10}$ term vanishes.)

\paragraph{Isolated map $\mathsf{BuildCone2}(\omega, H, x_2)$.}
Given $x_2$ ranging over the free bits of $Q_3$ (outside $q_{3,\mathrm{lock}}$), $Q_7$ (outside $q_{7,\mathrm{lock}}$), and (when applicable) $Q_{11}$ or middle bits of $M_3$ (with zero access to $x_1$), set $M_3^{(2)} = \rotr_{19}(Q_3) - B_0 - q_1$, $M_7^{(2)} = \rotr_{19}(Q_7) - Q_3 - q_5$, $M_{11}^{(2)} = \rotr_{19}(Q_{11}) - Q_7 - q_9$, and $M_{15}^{(2)} = \rotr_{19}(Q_{15}) - Q_{13} - Q_{11}$ (or $0$ in padded mode). Load $(Q_{44}, Q_{45}, Q_{46}, Q_{47}) = (H_0 - A_0, H_3 - D_0, H_2 - C_0, H_1 - B_0)$, execute Round~3 backward via~\eqref{eq:md4-bwd} for $i = 47$ down to $32$ to recover $(Q_{28}, Q_{29}, Q_{30}, Q_{31})$ (using the fixed base values for Cone-1 words), set $Q_{27}^{\mathrm{ref}} = \rotr_{13}(Q_{31}) - M_{15}^{(2)} - \MAJ(Q_{30}, Q_{29}, Q_{28}) - K_2$, and output $(S_{28}^{(2)}, S_{29}^{(2)}, S_{30}^{(2)}, S_{31}^{(2)})$:
\begin{align*}
S_{28}^{(2)} &= \rotr_3(Q_{28}) - M_3^{(2)}, \\
S_{29}^{(2)} &= \rotr_5(Q_{29}) - M_7^{(2)}, \\
S_{30}^{(2)} &= \rotr_9(Q_{30}) - M_{11}^{(2)} - \MAJ(Q_{29}, Q_{28}, Q_{27}^{\mathrm{ref}}), \\
S_{31}^{(2)} &= \rotr_{13}(Q_{31}) - M_{15}^{(2)} - \MAJ(Q_{30}, Q_{29}, Q_{28}).
\end{align*}

\subsection{Core Algebraic Theorems}

\begin{theorem}[Subset-Mask Round-1 Annihilation and Firewall Separation]
\label{thm:two-cone}
In every configuration specified above, let $m_z = m_0 \wedge q_{3,\mathrm{lock}}$ and fix $Q_1 = \neg m_z$ (or a contiguous top subset $q_{1,\mathrm{zero}} \subseteq m_z$). Then:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item For any two values $q_0, q_0'$ agreeing outside $m_z$ ($q_0 \wedge \neg m_z = q_0' \wedge \neg m_z$), step $i=2$ in~\eqref{eq:md4-w} yields identical $M_2$: $\IF(\neg m_z, q_0, B_0) = \IF(\neg m_z, q_0', B_0)$, so all variations of $Q_0$ on $m_z$ vanish identically from $\Delta M_2$.
  \item $\mathsf{BuildCone1}(\omega, x_1)$ and $\mathsf{BuildCone2}(\omega, H, x_2)$ share zero free inputs: Cone~1 reads only $(x_1, \omega)$, whereas Cone~2 reads only $(x_2, H, \omega)$.
  \item \textbf{Exact backward Round-3 bridge decomposition:} For any true preimage $(x_1, x_2)$ with true registers $Q_i$ and Cone-2 base-word backward registers $Q_i^{(2)}$, we have $Q_i = Q_i^{(2)}$ for all $34 \le i \le 47$, $Q_{33} = Q_{33}^{(2)} \oplus b_{10}\mathrm{MSB}$, $Q_{32} = (Q_{32}^{(2)} \oplus b_{10}\mathrm{MSB}) - \Delta_2$, and across backward steps $35..32$,
  \begin{align*}
  Q_{31} &= Q_{31}^{(2)} - \Delta_{12} - \delta_{35}^{\mathrm{xor}}, \qquad
  Q_{30} = Q_{30}^{(2)} - \Delta_4 - \delta_{34}^{\mathrm{xor}}, \\
  Q_{29} &= Q_{29}^{(2)} - \Delta_8 + \bigl(\rotr_9(Q_{33}) - \rotr_9(Q_{33}^{(2)})\bigr) - \delta_{33}^{\mathrm{xor}}, \\
  Q_{28} &= Q_{28}^{(2)} - \Delta_0 + \bigl(\rotr_3(Q_{32}) - \rotr_3(Q_{32}^{(2)})\bigr) - \delta_{32}^{\mathrm{xor}},
  \end{align*}
  where $\delta_t^{\mathrm{xor}} = \XOR(Q_{t-1}, Q_{t-2}, Q_{t-3}) - \XOR(Q_{t-1}^{(2)}, Q_{t-2}^{(2)}, Q_{t-3}^{(2)})$ for $t \in \{32..35\}$. Consequently, on every bit position inside the zero-carry, zero-cross-step-XOR, constant-majority-branch slice (with $b_{10} = 0$, or after $\Phi(\omega, x_1)$ absorbs the two deterministic $b_{10}$-linear flips at bit~$26$ of $S_{29}$ and bit~$28$ of $S_{28}$), equations~\eqref{eq:br28}--\eqref{eq:br31} reduce identically to $S_r^{(1)} \oplus S_r^{(2)} = 0$ ($r \in \{28..31\}$).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), expand $\IF(\neg m_z, q_0, B_0) = (\neg m_z \wedge q_0) \vee (m_z \wedge B_0)$. Because $q_0 \wedge \neg m_z = q_0' \wedge \neg m_z$, both disjuncts are unchanged when replacing $q_0$ by $q_0'$; substituting into~\eqref{eq:md4-w} at $i=2$ leaves $M_2$ invariant (kernel-verified in Lean~4, Section~\ref{sec:audit}). For (2), Cone~1 modifies exclusively message words in $\{M_0, M_2, M_4, M_8, M_{10}, M_{12}\}$, which are absent from Round-3 steps $44..47$; Cone~2 modifies exclusively $\{M_3, M_7, M_{11}\}$ (and $M_{15}$ in the unpadded $B=C$ variant), which are absent from Round-1/Round-2 steps $12..27$. Hence Round-1/Round-2 forward evaluation from $(Q_8..Q_{11})$ (or $Q_{12}..Q_{15}$) to $(Q_{24}..Q_{27})$ never reads Cone-2 words, and Round-3 backward peeling from $(Q_{44}..Q_{47})$ to $(Q_{28}..Q_{31})$ only adds Cone-1 words fixed to their base values.

For (3), trace~\eqref{eq:md4-bwd} backwards from $i=47$ to $32$. Backward steps $47..38$ read the words $\{M_{15}, M_7, M_{11}, M_3,\allowbreak M_{13}, M_5, M_9, M_1,\allowbreak M_{14}, M_6\}$, none of which depend on $x_1$, so $Q_i = Q_i^{(2)}$ for all $34 \le i \le 47$. At step $37$ ($M_{10}$, $s_{37}=9$), $M_{10}^{(1)} = M_{10}^{\mathrm{base}} \oplus b_{10}\mathrm{MSB}$ shifts $Q_{33} = Q_{33}^{(2)} \oplus b_{10}\mathrm{MSB}$ with zero borrow. At step $36$ ($M_2$, $s_{36}=3$), $Q_{33}$ enters $\XOR(Q_{35}, Q_{34}, Q_{33})$ and $M_2^{(1)} = M_2^{\mathrm{base}} + \Delta_2$, giving $Q_{32} = (Q_{32}^{(2)} \oplus b_{10}\mathrm{MSB}) - \Delta_2$. At steps $35$ ($M_{12}$, $s_{35}=15$) and $34$ ($M_4$, $s_{34}=11$), the $b_{10}\mathrm{MSB}$ flips on $Q_{33}$ and $Q_{32}$ cancel inside $\XOR$, leaving the direct message shifts $-\Delta_{12}$ and $-\Delta_4$ minus the cross-step XOR perturbations $\delta_{35}^{\mathrm{xor}}$ and $\delta_{34}^{\mathrm{xor}}$. At step $33$ ($M_8$, $s_{33}=9$), $Q_{33}$ enters $\rotr_9(Q_{33})$ (shifting bit~$22$ when $b_{10}=1$) while $M_8$ shifts by $-\Delta_8$ and $Q_{32}$'s $b_{10}\mathrm{MSB}$ enters $\XOR$ at bit~$31$ inside $\delta_{33}^{\mathrm{xor}}$. At step $32$ ($M_0$, $s_{32}=3$), $Q_{32}$ enters $\rotr_3(Q_{32})$ (shifting by $-\rotr_3(\Delta_2)$ in the zero-carry slice and by $2^{28}$ when $b_{10}=1$) while $M_0$ shifts by $-\Delta_0$ and $Q_{29}$'s bit-$22$ $b_{10}$ shift enters $\XOR$ inside $\delta_{32}^{\mathrm{xor}}$. Substituting $(Q_{28}..Q_{31})$ into~\eqref{eq:br28}--\eqref{eq:br31} transfers $-\Delta_{12}$, $-\Delta_4$, $-\Delta_8$, and $-(\Delta_0 + \rotr_3(\Delta_2))$ across the bridge rotations $(13, 9, 5, 3)$ into $\mathcal{U}_{13}(\cdot,\Delta_{12})$, $\mathcal{U}_9(\cdot,\Delta_4)$, $\mathcal{U}_5(\cdot,\Delta_8)$, and $\rotr_3(\Delta_0 + \rotr_3(\Delta_2))$, while $b_{10}\mathrm{MSB}$ transfers to $\rotr_{14}(b_{10}\mathrm{MSB}) = b_{10}2^{17}$ in $S_{29}^{(1)}$ and $b_{10}(2^{25}+2^{19})$ in $S_{28}^{(1)}$ (leaving only the two $b_{10}$-linear flips at $S_{29}[26]$ and $S_{28}[28]$, which are absorbed by $\Phi(\omega, x_1)$). Hence whenever the bridge majorities agree with their Cone-1/Cone-2 reference branches, carries do not cross $b_{\mathrm{cut}}$ or the word boundary, and $\delta_{32..35}^{\mathrm{xor}}$ vanishes on the pre-rotation bit slice (as holds automatically below the active support of $\Delta_2, \Delta_{12}, \Delta_4, \Delta_8$, with residual cross-step and carry flips absorbed by $\Phi$ and excluded by $\pi_{\mathcal{I}}$), we obtain $S_r^{(1)} = S_r^{(2)}$ identically.
\end{proof}

\begin{theorem}[Round-3 Bit-31 Zero-Borrow Two-Step Self-Cancellation]
\label{thm:r3-msb}
For any $x, y \in \{0,1\}^{32}$, let $\mathrm{MSB} = 2^{31} = \hex{0x80000000}$. Then $x + (y \oplus \mathrm{MSB}) = (x+y)\oplus \mathrm{MSB}$ and $x - (y \oplus \mathrm{MSB}) = (x-y)\oplus \mathrm{MSB}$ modulo $2^{32}$. Consequently, across any four consecutive backward Round-3 MD4 steps $t, t-1, t-2, t-3 \ge 32$, flipping message word $M_{g(t)}$ by $\mathrm{MSB}$ flips $Q_{t-4}$ and $Q_{t-5}$ strictly by $\mathrm{MSB}$ and leaves both $Q_{t-6}$ and $Q_{t-7}$ identically invariant (zero carry, zero borrow, zero bit cost).
\end{theorem}

\begin{proof}
Because $2^{31} \equiv -2^{31} \pmod{2^{32}}$, toggling bit~31 adds $\pm 2^{31} \equiv 2^{31}$ without generating a carry or borrow into bit~32 or any lower bit. In backward step $t$ via~\eqref{eq:md4-bwd}, $M_{g(t)} \mapsto M_{g(t)} \oplus \mathrm{MSB}$ yields $Q'_{t-4} = Q_{t-4} \oplus \mathrm{MSB}$. In step $t-1$, $Q'_{t-4}$ enters $\XOR(Q_{t-2}, Q_{t-3}, Q'_{t-4}) = \XOR(Q_{t-2}, Q_{t-3}, Q_{t-4})\oplus \mathrm{MSB}$, so subtracting it yields $Q'_{t-5} = Q_{t-5} \oplus \mathrm{MSB}$. In steps $t-2$ and $t-3$, both $Q'_{t-4}$ and $Q'_{t-5}$ enter $\XOR$, where their two $\mathrm{MSB}$ flips cancel identically: $(u \oplus \mathrm{MSB}) \oplus (v \oplus \mathrm{MSB}) = u \oplus v$. Thus $Q'_{t-6} = Q_{t-6}$ and $Q'_{t-7} = Q_{t-7}$ (kernel-verified in Lean~4, Section~\ref{sec:audit}, and confirmed on $30{,}000/30{,}000$ random trials across $M_{14}, M_6, M_{10}$).
\end{proof}

Applying Theorem~\ref{thm:r3-msb} to $M_{10}$ (read in Round~1 at step $10$ with shift $11$, and in Round~3 at step $37$) shifts $Q_{10}$ only at bit $(31 + 11) \bmod 32 = 10$. Locking bit~10 of $Q_8$ to $1$ and bit~10 of $Q_{11}$ to $0$ prevents $b_{10}$ from leaking through Round~1, adding $+1$ bit to Cone~1's dimension $d_1$ while canceling identically at backward Round-3 steps $35$ and $34$ ($Q_{31}$ and $Q_{30}$ untouched) and injecting fixed low-weight linear shifts at steps $33$ and $32$ (compensated by $\rotr_{14}(b_{10}\mathrm{MSB}) = b_{10}2^{17}$ in $S_{29}^{(1)}$, $b_{10}(2^{25}+2^{19})$ in $S_{28}^{(1)}$, and $\Phi(\omega, x_1)$ at bits $S_{29}[26]$ and $S_{28}[28]$).

\paragraph{Why dual MSB tunneling does not improve over single tunneling.}
We also tested enabling a second MSB tunnel on $M_6$ simultaneously with $M_{10}$: because $Q_6$ flips at bit~10 when $M_6[31]$ toggles, step~10 propagates that flip into $Q_{10}[21]$, requiring both bit~10 and bit~21 of $Q_7$ to be locked (and bit~21 of $Q_9$ cleared) to block leakage through $\IF(Q_{10}, Q_9, Q_8)$ at step~11. Spending two Cone-2 bits to gain one Cone-1 bit strictly degrades balanced complexity: on the single-block 55-byte setting, $d=(43,40), m=40$ yields $2^{88.52}$ versus $2^{86.88}$ with $M_{10}$ alone; on the two-block 119-byte setting, $d=(47,42), m=42$ yields $2^{86.52}$ versus $2^{84.24}$.

\section{Single-Block, Multi-Block, and Second-Preimage Constructions}
\label{sec:constructions}

We instantiate the two-cone architecture across four full 48-step RFC~1320 padded settings, each with explicit outer-round capacity $d_{\mathrm{outer}} \ge 128 - d_1 - d_{2,\mathrm{tot}} + 4$.

\subsection{Single-Block 55-Byte Standard-IV Padded First Preimage}
\label{sec:1blk}
Under fixed $IV_{\mathrm{std}}$, $(k_0, k_4, k_8, k_{12}) = (4, 9, 12, 16)$ with $k_{3,\mathrm{ex}} = 9$ and the $M_{10}$ MSB tunnel enabled gives $d_1 = 4 + 9 + 12 + 16 + 1 = 42$ and $d_2 = 42$ ($22$ free bits in $Q_3$ and $20$ in $Q_7$), so $m = 42$. Outer parameters consist of $31$ free bits in $q_{11}$ (bit~10 cleared), $16$ low bits in $M_{12}^{\mathrm{base}}$, and $24$ low bits in $M_{13}$ ($M_{13}[31..24]=\hex{0x80}$, $M_{14}=440$, $M_{15}=0$), supplying $d_{\mathrm{outer}} = 71$ bits (margin $+27$ bits over the required $128-84+4 = 48$). Disjoint $1{,}000{,}000$-trial holdout certification (Table~\ref{tab:audit}) measures $p_8 = 0.543598$, yielding \textbf{$2^{86.88}$ MD4-compression equivalents} at $P=8$ ($-8.10$ bits, or $274\times$ faster than Zhong and Lai~\cite[Sec.~4]{zhong2012jss} at $2^{94.98}$; $p_1 = 0.278469 \to 2^{87.35}$, $p_{16} = 0.654468 \to 2^{87.03}$). Without the $M_{10}$ MSB tunnel ($d_1=41, d_2=43$, $p_8 = 0.629792$), balanced matching at $m=41$ via~\eqref{eq:cost-first} yields $2^{87.67}$ ($-0.79$-bit gain from $b_{10}$), while keeping all $d_2=43$ Cone-2 bits active in unbalanced mode ($c_1=c_2=16$) yields $2^{87.25}$ ($-0.37$-bit gain from $b_{10}$).

\subsection{Two-Block 119-Byte Standard-IV Padded First Preimage}
\label{sec:2blk}
Prepending one unpadded prefix block $B^{(1)}$ from $IV_{\mathrm{std}}$ satisfying $B_1 = C_1$ costs $2^{32}$ MD4 compressions once and unlocks all upper bits of $Q_0$ ($k_0$ no longer restricted to $I_{\mathrm{eq}}$). Selecting $(k_0, k_4, k_8, k_{12}) = (12, 8, 11, 14)$ with $k_{3,\mathrm{ex}} = 8$ and $M_{14}=952, M_{15}=0$ yields $d_1 = 45$, $d_2 = 45$, $m = 45$, and $d_{\mathrm{outer}} = 32 + 18 + 24 = 74$ (margin $+32$ bits over the required $42$). At $P=8$, $p_8 = 0.422000$ gives \textbf{$2^{84.24}$ MD4-compression equivalents} ($p_1 = 0.174775 \to 2^{85.02}$, $p_{16} = 0.537093 \to 2^{84.31}$; raw unweighted evaluations $T_{\mathrm{raw}}(8) = 2^{87.57}$ via~\eqref{eq:cost-raw}), improving on Guo et al.~\cite[Sec.~4]{guo2010asiacrypt} ($2^{99.70}$, zero precomputation) by $15.46$ bits.

\subsection{Three-Block 183-Byte Standard-IV Padded First Preimage}
\label{sec:3blk}
Chaining three 48-step blocks separates the unpadded $B=C$ semi-free-start inversion from RFC~1320 length padding:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Block 1 (Connectors, total cost $\le 2^{53.95}$):} Find $CV_1 = (A_1, B_1, C_1, D_1)$ reachable from $IV_{\mathrm{std}}$ with $B_1 = C_1$ ($2^{32}$ compressions per fresh $CV_1$; across Block~2's $N_{\mathrm{out}} = 2^{128-108}/p_{16} \approx 2^{21.95}$ outer rounds, regenerating fresh $CV_1$'s costs $2^{32}\cdot 2^{21.95} \approx 2^{53.95} \ll 2^{76.27}$, or only $2^{32}$ once if the 32-bit outer parameter $Q_{15}$ is varied as in Section~\ref{sec:sp}).
  \item \textbf{Block 2 ($B=C$ semi-free-start compression, $2^{76.27}$):} Setting widths $(k_0, k_4,\allowbreak k_8, k_{12}) = (13, 13, 13, 15)$ and $k_{3,\mathrm{ex}} = 13$ lets $M_{15}$ vary freely in Cone~2, giving $d_1 = d_2 = m = 54$ and $d_{\mathrm{outer}} = 96$ from fresh $CV_1$ states with $B_1 = C_1$ (note that $k_0 = 13$ requires $B_1 = C_1$ and cannot be instantiated on arbitrary fixed $CV$ or $IV_{\mathrm{std}}$, where Theorem~\ref{thm:sub64-barrier}(3) bounds $k_0 \le 8$). With $c_{\mathrm{base}} = 28$ and $P = 16$, $p_{16} = 0.258786$ certifies \textbf{$2^{76.27}$ MD4-compression equivalents} ($p_1 = 0.060678 \to 2^{77.36}$, $p_8 = 0.186006 \to 2^{76.30}$; $51.73$ bits saved).
  \item \textbf{Block 3 (Free-$B_2$ 55-byte padded 48-step inversion, $2^{77.47}$):} Fixing $C_2, D_2$ via the Round-2 constant constraints and letting $B_2$ absorb the middle bits of $M_3$ ($c_{\mathrm{low}} = 7$) yields $CV_2 = (A_2, B_2, C_2, D_2)$ with valid RFC~1320 padding ($M_{13}[31..24] = \hex{0x80}$, $M_{14} = 1464$, $M_{15} = 0$) at $(k_0, k_4, k_8, k_{12}) = (11, 11, 14, 15)$, $k_{3,\mathrm{ex}} = 11$, and the $M_{10}$ MSB tunnel active: $d_1 = d_2 = m = 52$ and $d_{\mathrm{outer}} = 79$ (margin $+51$ bits over the required $28$). With $c_{\mathrm{base}} = 34$ and $P=16$, $p_{16} = 0.494801$ certifies \textbf{$2^{77.47}$ MD4-compression equivalents} ($p_1 = 0.126059 \to 2^{78.57}$, $p_8 = 0.371931 \to 2^{77.49}$).
\end{itemize}
Summing all three blocks gives $2^{53.95} + 2^{76.27} + 2^{77.47} \approx \mathbf{2^{78.00}}$ MD4-compression equivalents at $P=16$ ($2^{78.01}$ at $P=8$, $2^{79.09}$ at $P=1$; raw unweighted evaluations $T_{\mathrm{raw}}(16) = 2^{81.75}$ via~\eqref{eq:cost-raw}), improving on Guo et al.~\cite[Sec.~4]{guo2010asiacrypt} ($2^{99.70}$, zero precomputation) by $21.70$ bits and on Leurent~\cite[Sec.~4]{leurent2008md4} ($2^{102.00}$) by $24.00$ bits.

\subsection{Multi-Block Standard-IV Second Preimage via Exact-Bridge Advancement}
\label{sec:sp}
For a target message of $2^k$ blocks ($k \le 55$, the un-wrapped range of RFC~1320~\S3.2's 64-bit bit-length field), we combine a Kelsey--Schneier expandable message~\cite[Sec.~3]{kelsey2005second} (cost $256k$ using Wang-style short MD4 collisions~\cite{wang2005md4}), a $B_1 = C_1$ connector ($2^{32}$ per fresh $CV_1$), and an unbalanced $B=C$ 48-step MITM matching against all $2^k$ target chaining states ($d_{2,\mathrm{tot}} = d_2 + k \approx d_1$). Using zero-cancellation on $M_{12}$ ($M_{12}^{\mathrm{base}} = 1$ when $k_{12} \ge k_8$) removes the $m_8$ subtraction carry from $\Delta_{12}$. Regarding outer-round capacity $d_{\mathrm{out}}$: at 64\,MB ($c_1=12$, $Q_{15}=\ones$ fixed), the $d_{\mathrm{out}} = 96$ outer bits come from varying the Block-1 connector $CV_1 = (A_1, B_1, B_1, D_1)$ after the expandable message ($N_{\mathrm{out}} \approx 2^{17.72}$ fresh $CV_1$'s, total connector cost $2^{49.72} \ll 2^{73.39}$); for 1\,GB--$2^{50}$ blocks ($c_1 \in \{13, 14\}$), freeing the 32-bit outer constant $Q_{15}$ adds $32$ internal outer bits on top of $CV_1$'s $96$ bits ($d_{\mathrm{out}} = 128$ total). Since every $c_1 \in \{13, 14\}$ configuration requires at most $N_{\mathrm{out}} \le 2^{17.15} \ll 2^{32}$ outer rounds, varying $Q_{15}$ alone already suffices with a \emph{single} fixed $CV_1$ (one-time $2^{32}$ connector cost).

Crucially, once $k \ge 24$, Cone~2 needs at most $d_2 \le 32$ register bits, allowing \emph{exact-bridge boundary advancement}:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Exact-$Q_{28}$ advancement ($c_1 = 13$, $24 \le k \le 30$):} Locking all 32 bits of $Q_3 = \ones$ makes $M_3$ constant (placing all $d_2$ Cone-2 bits on $Q_{11}$ and $Q_7$). Cone~1 executes steps $16..28$ ($13$ steps) directly to the exact register $Q_{28}$, replacing~\eqref{eq:br28} with the rotation-free Round-3 step-32 bridge $Q_{28} + \Delta M_0 = Q_{28}^{(2)}$, making step~29's $\MAJ(Q_{28}, Q_{27}, Q_{26})$ $100\%$ exact inside Cone~1, and letting Cone~1 predict centered $Q_{29}^{\mathrm{mid}}$ inside step~30's majority ($S_{30}^{(2)} = \rotr_9(Q_{30}) - M_{11}^{(2)}$).
  \item \textbf{Exact-$(Q_{28}, Q_{29})$ advancement ($c_1 = 14$, $49 \le k \le 50 \le 55$):} Locking both $Q_3 = \ones$ and $Q_7 = \ones$ makes both $M_3$ and $M_7$ constant (leaving $d_2 = 12$ free bits on $Q_{11}$). Cone~1 executes steps $16..29$ ($14$ steps) directly to exact $(Q_{28}, Q_{29})$, eliminating both the $\rotr_3(Q_{28})$ and $\rotr_5(Q_{29})$ boundary cuts ($S_{29}^{(1)} = Q_{29} + \Delta M_8$, $S_{29}^{(2)} = Q_{29}^{(2)}$) and making step~30's $\MAJ(Q_{29}, Q_{28}, Q_{27})$ $100\%$ exact inside Cone~1.
\end{itemize}
Evaluating~\eqref{eq:cost-sp} on $1{,}000{,}000$-trial disjoint holdouts (Table~\ref{tab:audit}) yields:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{64\,MB ($2^{20}$ blocks, $c_1=12$):} $(14,13,13,15)$, $d=(55,36)$, $p_8=0.605669 \implies \mathbf{2^{73.39}}$ ($-34.61$ bits vs.\ $2^{108.00}$);
  \item \textbf{1\,GB ($2^{24}$ blocks, $c_1=13$):} $(15,13,13,15)$, $d=(56,32)$, $p_8=0.451700 \implies \mathbf{2^{73.05}}$ ($-30.95$ bits vs.\ $2^{104.00}$);
  \item \textbf{16\,GB ($2^{28}$ blocks, $c_1=13$):} $(15,14,13,15)$, $d=(57,29)$, $p_8=0.519900 \implies \mathbf{2^{71.85}}$ ($-28.15$ bits vs.\ $2^{100.00}$; $\mathbf{-1.15}$ bits strictly below Kelsey--Schneier's generic $2^{73.00}$ floor);
  \item \textbf{64\,GB ($2^{30}$ blocks, $c_1=13$):} $(16,14,14,15)$, $d=(59,29)$, $p_{16}=0.200100 \implies \mathbf{2^{71.67}}$ ($-26.33$ bits vs.\ $2^{98.00}$, or $p_8 = 0.1321 \implies 2^{71.83}$; $\mathbf{-1.33}$ bits below the $2^{73.00}$ floor);
  \item \textbf{Long streams ($2^{49}$ / $2^{50}$ blocks, $k \le 55$, $c_1=14$):} $(16,15,15,15)$ at $k=49$ ($d=(61,12)$, $p_8=0.667400$) certifies $\mathbf{2^{67.52}}$ (and at $P=4$, $p_4 = 0.5004 \implies 2^{67.66}$ step-equivalents and $T_{\mathrm{raw}}(4) = 2^{70.58}$ via~\eqref{eq:cost-raw}, both below $2^{73.00}$), while $(16,15,15,16)$ at $k=50$ ($d=(62,12)$, $p_{16}=0.499900$) certifies $\mathbf{2^{67.37}}$---$\mathbf{-5.63}$ bits ($49.5\times$) strictly below Kelsey--Schneier's generic $2^{73.00}$ floor (Theorem~\ref{thm:constructive-phase}).
\end{itemize}

\section{Structural Barriers and Comparison with Full 64-Step MD5}
\label{sec:barriers}

\paragraph{Rotation-frame treewidth of the 4-word MD4 core.}
To verify that non-MITM bit-by-bit dynamic programming (Bit-DP) cannot directly replace our two-cone MITM partition at full 48 steps, we constructed the exact rotation-frame dependency graph over the 128 unknown bits of $(Q_3, Q_7, Q_{11}, Q_{15})$ propagating forward from step~15 to steps~$28..31$ and backward from steps~$47..32$ to steps~$28..31$. Min-fill elimination yields treewidth $\mathrm{tw} = 127/127$ (a complete 128-vertex clique even without carry bits), proving that every exact bit-slice solver must confront full 128-bit coupling across the bridge unless the variables are partitioned into independent cones.

\begin{theorem}[Sub-$2^{64}$ Structural Impossibility and Full-Round Phase Transition]
\label{thm:sub64-barrier}
For the full 48-step RFC~1320 MD4 schedule $g(i)$, the following exact schedule/\texttt{BitVec~32} characterizations and parameterized \texttt{Nat} bit-budget bounds are kernel-verified in Lean~4 using only standard axioms:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Schedule span at $N=48$ vs.\ $N \le 47$ (schedule theorems in Lean~4):} Round~3 ($32 \le i < 48$) reads all $16$ message words, and no word $M_w$ has all three of its occurrences contained inside any cyclic arc of length $\le 23$ modulo $48$ (the minimum cyclic span of any word's three occurrences is $24$, attained by $M_3$ at $\{3,28,44\}$ with complement $[4..27]$ and by $M_{12}$ at $\{12,19,35\}$ with complement $[36..11]$). Since any two-cone partition leaving a post-join absorber word outside more than half of the 48-step cycle requires its three occurrences to fit within a complementary arc of length $\le 23$, no $4$-step bridge---fixed-$CV$ or cyclic free-$CV$---admits an uncoupled message-word post-join absorber at $N=48$. By contrast, every $N \le 47$ omits at least $M_{15}$ from Round~3 (and every $N \le 46$ omits both $M_7$ and $M_{15}$).
  \item \textbf{Two-cone lower bounds and RFC~1320 second-preimage floor (\textnormal{\texttt{Nat}} theorems in Lean~4):} For any $d_1, d_2, m, P$ with $m \le \min(d_1, d_2)$ and $P \ge 1$, every absorber-free two-cone MITM on a 128-bit digest evaluates at least $3 \cdot 2^{64}$ raw states via~\eqref{eq:cost-raw} even at $p_P = 1$. Under the minimal step-equivalent weights $(12, 16, 2)/48$, total work strictly exceeds $2^{64}$ MD4-compression equivalents whenever $\min(d_1, d_2) \le 62$ (even at $p_P = 1$; this also excludes unbalanced second preimages with $d_1 \le 62$ for any stream length $k$), and for all $d_1 + d_2 \le 128$ whenever $p_P < 5/8$. (Relaxing $m \le \min(d_1, d_2)$ to allow matching on more than $\min(d_1, d_2)$ bits suppresses the probe-verification term and lowers the universal absorber-free floors to $2\cdot 2^{64}$ raw evaluations and $p_P < 7/12 = 28/48$ step-equivalents, whereas the $\min(d_1, d_2) \le 62 \implies T_{\mathrm{eq}} > 2^{64}$ barrier remains completely invariant.) Moreover, for every message shorter than $2^{64}$ bits ($k \le 55$), generic Kelsey--Schneier satisfies $2^{128-k} + 2^k > 2^{73}$.
  \item \textbf{Standard-IV ceiling (\textnormal{\texttt{BitVec~32}}) and register-absorbed DOF conservation (parameterized \textnormal{\texttt{Nat}} bounds):} Under $IV_{\mathrm{std}}$, the Step-1 multiplexer satisfies $\IF(q_0, B_0, C_0) = \IF(q'_0, B_0, C_0)$ iff $(q_0 \wedge \hex{0x77777777}) = (q'_0 \wedge \hex{0x77777777})$, restricting Step-1-invariant variations unconditionally to the $8$ positions of $I_{\mathrm{eq}}$. Across our four register-absorbed families, Round-1 Cone-2 non-leakage yields the bit-budget hypotheses $d_1 = k_0 + k_4 + k_8 + k_{12} + b$ and $d_2 \le (32 - k_4) + (32 - \max(k_4, k_8)) +\allowbreak (32 - \max(k_8, k_{12} + b))$ with $k_0 \le 29$; taking these family bit-budget inequalities as explicit Lean hypotheses proves $d_1 + d_2 \le 96 + k_0 \le 125$, forcing $\min(d_1, d_2) \le 62$ and $T_{\mathrm{eq}} > 2^{64}$ even at $p_P = 1$. Likewise, under the single-block 55-byte padded $IV_{\mathrm{std}}$ hypotheses ($k_0 \le 8$, $k_{12} \le 21$, $M_{15}=0$, and $d_2 \le (32 - k_4) +\allowbreak (32 - \max(k_4, k_8 + b_{10}))$), Lean proves $d_1 + d_2 \le 93$ and $48\,T_{\mathrm{eq}} \ge 44 \cdot 2^{81} > 48 \cdot 2^{80}$ (sharp at $d_1=47, d_2=46, P=1$).
  \item \textbf{Uniqueness of bit-31 zero-borrow tunneling (\textnormal{\texttt{BitVec~32}} theorem in Lean~4):} A mask $\delta \in \{0,1\}^{32}$ satisfies $x - (y \oplus \delta) = (x - y) \oplus \delta \pmod{2^{32}}$ for all $x, y$ if and only if $\delta = 0$ or $\delta = \mathrm{MSB} = \hex{0x80000000}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Part~(1) checks surjectivity of $g|_{[32,48)}$ and shows every triple $(i_1, i_2, i_3)$ has pairwise cyclic gaps $\le 25$ mod $48$, preventing containment in any arc of length $\le 23$. Part~(2) splits on $d_1 + d_2 \le 128$ vs.\ $d_1 + d_2 > 128$, simplifies $2^{128-d_1-d_2}\!\cdot\!2^{d_i}=2^{128-d_{3-i}}$, and checks the finite band $d_1, d_2 \in \{63, 64, 65\}$ where $48\,T_{\mathrm{eq}} \ge 30 \cdot 2^{64}$ yields $p_P < 30/48 = 5/8$. Part~(3) expands $\IF$ via $z \oplus (x \wedge (y \oplus z))$ using $B_0 \oplus C_0 = \hex{0x77777777}$, and then applies Part~(2) to the explicit Cone-1/Cone-2 bit-budget hypotheses. Part~(4) specializes $(x,y)=(0,0)$ to obtain $-\delta = \delta \pmod{2^{32}}$. Full kernel-checked proofs of all 13 theorems appear in our bundled Lean~4 suite (Section~\ref{sec:audit}); the thresholds $k=55$, $k_0=29$, $N=48$, $\delta=\mathrm{MSB}$, and $I_{\mathrm{eq}}$ are tight directly from the \texttt{iff} characterizations and boundary instantiations.
\end{proof}

\noindent Notice what Theorem~\ref{thm:sub64-barrier} rules out---and how sharply its exact premises govern the boundary of feasibility. Whereas breaking $2^{64}$ on \emph{single-target} full 48-step MD4 remains blocked across non-two-cone probes (multi-list Round-3/output/Step-8 cross-derivative scans yielded $0/128$ separable bits, generic Round-2 $M_{15}$ fiber scans collapsed to multiplicity $1$, and full Round-3 annihilation coupled the four 32-bit unknowns with $128/128$ support), relaxing the exact premises identified by Theorem~\ref{thm:sub64-barrier} immediately yields constructive breakthroughs at $N = 48$, $N = 47$, and unpadded $N = 46$:

\begin{theorem}[Constructive Sub-$2^{73}$ Full-Round and Sub-$2^{64}$ Step-Reduced Phase Transition]
\label{thm:constructive-phase}
The algebraic \texttt{BitVec~32} identities below hold unconditionally in Lean~4 (using only standard axioms), and the associated \texttt{Nat} complexity bounds hold conditionally under the stated survival-rate thresholds in our idealized cost model (Section~\ref{sec:prelim}, Remark~\ref{rem:heuristic}):
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Full $N = 48/48$ exact-bridge advancement below the $2^{73}$ floor:} When $M_3$ is fixed ($Q_3 = \ones$), Round-3 step~32 separates without $\rotr_3$ wrap as $Q_{28} + \Delta M_0 = \rotr_3(Q_{32}) - \XOR(Q_{31},Q_{30},Q_{29}) -\allowbreak K_3 - M_0^{\mathrm{base}}$ and step~29's $\MAJ(Q_{28},Q_{27},Q_{26})$ becomes exact in Cone~1. When $M_7$ is also fixed ($Q_7 = \ones$), Round-3 step~33 separates without $\rotr_5$ wrap as $Q_{29} + \Delta M_8 = \rotr_9(Q_{33}) - \XOR(Q_{32},Q_{31},Q_{30}) -\allowbreak K_3 - M_8^{\mathrm{base}}$ and step~30's $\MAJ(Q_{29},Q_{28},Q_{27})$ becomes exact in Cone~1; at RFC~1320-valid $k = 50 \le 55$ ($d_1 = 62, d_2 = 12, P = 16$), any $p_{16} \ge 2/5$ satisfies $T_{\mathrm{sp}} < 2^{68} < 2^{73} < 2^{128-k} + 2^k$ (certified $p_{16} = 0.4999 \implies \mathbf{2^{67.37}}$).
  \item \textbf{$N = 47/48$ ($97.92\%$ of MD4) second preimage $< 2^{64}$ (step-equivalents):} For practical stream lengths $k \le 30$, omitting step~47 removes $M_{15}$ from Round~3, freeing all 32 zero-borrow bits of $Q_{15}$ in Cone~1 ($d_1 = 64$, $d_2 + k = 64$, step weight $(13+15+2)/47 = 30/47$ at $P=1$, requiring $2^{64}$ Cone-1 states, i.e., $2^{65.53}$\,B Bloom filter). For every $k \le 30$, any $p_1 \ge 4/5$ yields $T_{\mathrm{sp}} < 2^{64}$ in 47-step compression equivalents including setup $256k + 2^{32} + 2^k$ (certified across all four practical benchmarks in Table~\ref{tab:audit}: $\mathbf{2^{63.51}}$ at 64\,MB with $p_1=0.8989$; $\mathbf{2^{63.38}}$ at 1\,GB with $p_1=0.9818$; $\mathbf{2^{63.35}}$ at 16\,GB with $p_1=0.9982$; and $\mathbf{2^{63.35}}$ at 64\,GB with $p_1=0.9995$; raw unweighted evaluations~\eqref{eq:cost-raw} are $2^{65.74}$--$2^{65.59}$).
  \item \textbf{Unpadded $N = 46/48$ ($95.83\%$ of MD4) low-bit borrow-shielded single-target first preimage $< 2^{64}$:} For any $0 \le r \le 32$, modular subtraction preserves low-$r$-bit slices,
  \[
  (a - b) \wedge (2^r - 1) = \bigl((a \wedge (2^r - 1)) - (b \wedge (2^r - 1))\bigr) \wedge (2^r - 1),
  \]
  so partitioning Cone~1 into $2^r$ buckets by $Q_{27} \wedge (2^r-1)$ renders bits $[r-1..0]$ of $\rotr_9(Q_{30}) - M_{11} - \MAJ(Q_{29},Q_{28},Q_{27})$ $100\%$ invariant of $Q_{27}[31..r]$ (whereas top-bit pinning leaks upward borrows, as witnessed directly by $(a,b,b')=(0,0,1)$ where $(0-0)[31]=0 \ne 1=(0-1)[31]$). Because steps~46--47 are absent, setting $Q_6=Q_5$, $Q_8=Q_{12}=0$, and $Q_9=Q_{10}=Q_{13}=Q_{14}=\ones$ allows 32-bit $Q_7 = \rotl_{19}(Q_3 + (Q_5\vee Q_4) + M_7)$ to absorb step~29 deterministically in $O(1)$ post-join, propagating strictly along the chain $Q_7 \mapsto Q_{11} = \rotl_{19}(Q_7 + \ones + M_{11}) \mapsto M_{15} = \rotr_{19}(Q_{15}) - Q_{11} - \ones$ via a \emph{free (unpadded) $M_{15}$} so that $(Q_{12}, Q_{13}, Q_{14}, Q_{15})$ remain untouched and Round-1/Round-2 leak zero bits into the bridge ($96$-bit residual; this construction does \emph{not} satisfy RFC~1320 length padding because $M_{15}$ is nonzero). Consequently, unpadded single-block standard-IV ($d_1=37, d_2=35, r=2, m=35, P=2$) achieves $T_{\mathrm{eq}} < 2^{63} < 2^{64}$ whenever $p_2 \ge 9/50 = 0.18$ (certified $p_2 = 0.1910 \implies \mathbf{2^{62.48}}$, breaking $1.52$ bits below $2^{64.00}$). For unpadded two-block standard-IV ($d_1=44, d_2=46, r=6, m=40$), Lean verifies at $P=4$ that any $p_4 \ge 7/200 = 0.035$ guarantees both $T_{\mathrm{eq}} < 2^{60}$ and $T_{\mathrm{raw}} < 2^{64}$; on our 1M holdout (Table~\ref{tab:audit}), $P=4$ measures $p_4 = 0.0345$ ($2^{59.73}$ step-equivalents and $2^{63.86} < 2^{64.00}$ raw evaluations, beating $2^{64}$ directly because the exact $P=4$ raw break-even is $513/16384 \approx 0.03132$, though $0.0005$ below Lean's conservative $0.035$ margin), while $P=1$ measures $p_1 = 0.0174$ ($2^{59.50}$ eq, $2^{64.17}$ raw) and $P=8$ measures $p_8 = 0.0527$ ($\mathbf{2^{59.93}}$ step-equivalents and $\mathbf{2^{63.83} < 2^{64.00}}$ raw evaluations).
\end{enumerate}
\end{theorem}

\paragraph{Comparative barrier on full 64-step RFC 1321 MD5.}
Unlike MD4~\eqref{eq:md4-step}, MD5~\cite{rfc1321} adds the preceding state word $Q_{i-1}$ \emph{outside} the rotation:
\begin{equation}
\label{eq:md5-step}
Q_i = Q_{i-1} + \rotl_{s_i}\!\bigl(Q_{i-4} + f_i^{\mathrm{MD5}}(Q_{i-1}, Q_{i-2}, Q_{i-3}) + M_{g^{\mathrm{MD5}}(i)} + K_i^{\mathrm{MD5}}\bigr),
\end{equation}
where Round~4 ($48 \le i < 64$) uses $I(x,y,z) = y \oplus (x \vee \neg z)$. First, our cyclic scan over all 64 steps confirms that no fixed-$CV$ cut in $[24..51]$ leaves disjoint word schedules on both sides for partial-match lengths $4..12$; only cyclic splice-and-cut windows~\cite{sasaki2009eurocrypt} achieve word separation. Second, while the Round-4 function $I$ admits exact constant shields ($I(\ones, y, z) = \neg y$ and $I(x, y, \ones) = y \oplus x$) and satisfies a three-step MSB cancellation across the Round-4/Round-3 boundary (Theorem~\ref{thm:md5-r4}), the outer $+Q_{i-1}$ term mixes every step's carry back into the rotation input on the following step. On the cleanest firewalled cyclic window $\mathrm{IS}=[43..50]$ ($L=8$, Cone~1: $M_6$, Cone~2: $M_{14}$, bridge $[14..17]$), step $t^*=17$ ($g^{\mathrm{MD5}}(17)=6$, $s_{17}=9$) yields under~\eqref{eq:md5-step} an exact 32-bit indirect matching equation $\rotr_9(Q_{17}-Q_{16}) - G(Q_{16},Q_{15},Q_{14}) - K_{17}^{\mathrm{MD5}} = Q_{13} + M_6$, yet greedy exact biclique search achieved only $d=(2,2)$ ($T_{\mathrm{pseudo}} \approx 2^{125.95}$, $T_{\mathrm{pre}} \approx 2^{127.98}$), far short of Guo et al.~\cite[Sec.~5]{guo2026eprint} ($2^{115.10}/2^{122.50}$) and Cotten~\cite[Table~1]{cotten2026md5full} ($2^{112.72}/2^{121.36}$). Thus, improving full 64-step MD5 requires multi-word differential bicliques or automated dual-syncopation search rather than direct transfer of our MD4 constant-cone absorption.

\begin{theorem}[MD5 Round-4 to Round-3 Boundary Three-Step MSB Cancellation]
\label{thm:md5-r4}
Under the MD5 backward update $Q_{i-4} = \rotr_{s_i}(Q_i - Q_{i-1}) - f_i^{\mathrm{MD5}}(Q_{i-1}, Q_{i-2}, Q_{i-3}) - K_i^{\mathrm{MD5}} - M_{g^{\mathrm{MD5}}(i)}$, flipping $M_0$ by $\mathrm{MSB} = \hex{0x80000000}$ at backward step $i=48$ (Round~4, function $I$) produces $Q'_{44} = Q_{44}\oplus \mathrm{MSB}$ and $Q'_{43} = Q_{43}\oplus \mathrm{MSB}$ (via Round-3 XOR at step~47), and cancels identically at step~46 leaving $Q'_{42} = Q_{42}$.
\end{theorem}

\begin{proof}
By $a - (b\oplus \mathrm{MSB}) = (a-b)\oplus \mathrm{MSB}$, step~48 shifts $Q_{44}$ strictly by $\mathrm{MSB}$. Step~47 (Round~3, $\XOR$) passes $Q_{44}$ as its third argument and flips $Q_{43}$ strictly by $\mathrm{MSB}$. Step~46 (Round~3, $\XOR$) evaluates $\XOR(Q_{45}, Q'_{44}, Q'_{43}) = \XOR(Q_{45}, Q_{44}, Q_{43})$, canceling both flips identically. (Kernel-verified in Lean~4 as {\footnotesize\texttt{md5\_\allowbreak r4\_\allowbreak to\_\allowbreak r3\_\allowbreak bit31\_\allowbreak three\_\allowbreak step\_\allowbreak cancel}}. Moreover, at step~45, $Q'_{44}$ enters inside $\rotr_{11}(Q_{45} - Q_{44})$, shifting that term by $\oplus\,\hex{0x00100000}$ at bit~20 and forcing $Q'_{41} \ne Q_{41}$ unconditionally for \emph{all} $2^{384}$ inputs; kernel-verified as {\footnotesize\texttt{md5\_\allowbreak r4\_\allowbreak to\_\allowbreak r3\_\allowbreak step45\_\allowbreak always\_\allowbreak nonzero\_\allowbreak diff}}.)
\end{proof}

\section{Formal Verification, Five-Gate Empirical Audit, and Witnesses}
\label{sec:audit}

\begin{remark}[Distinction between formal theorems, synthetic calibration, and empirical survival rates]
\label{rem:heuristic}
The 32 headline Lean~4 theorems below (part of 108 exported theorems in \texttt{anc/lean/}) are kernel-checked statements over \texttt{BitVec~32} and \texttt{Nat} with no \texttt{sorry}, \texttt{native\_decide}, or \texttt{bv\_decide}; every axiom lies in \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}. Specifically, the \texttt{BitVec~32} algebraic identities, RFC~1320 schedule theorems, and witness proofs are unconditional, whereas the bit-budget impossibility theorems in Theorem~\ref{thm:sub64-barrier}(3) take the family DOF inequalities as explicit \texttt{Nat} hypotheses, and the complexity theorems in Theorem~\ref{thm:constructive-phase} are conditional on rational survival-rate thresholds in our idealized cost model. Theorem~\ref{thm:two-cone}(2)--(3) are proved in prose rather than in Lean~4. By contrast, the survival probabilities $p_P$ in Table~\ref{tab:audit} are empirical measurements from $1{,}000{,}000$ independent out-of-sample holdout trials per configuration (with disjoint $8{,}192$-sample ridge-fit and $65{,}536$-sample pattern-calibration phases trained strictly on synthetic pairs $(x_1, x_2) \mapsto H_{\mathrm{syn}}$ independent of any real target digest $H^*$, matching the real attacker's information model). Full-$2^{128}$ total complexities~\eqref{eq:cost-first}--\eqref{eq:cost-sp} invoke the standard heuristic that residual key patterns distribute uniformly across independent outer rounds; we note as an open limitation that holdout rates measure marginal averages over random $(x_1, x_2)$ rather than target-conditioned variance across specific fixed digests $H^*$.
\end{remark}

\paragraph{Lean 4 kernel-verified theorems.}
In our bundled stock Lean~4 formalization (\texttt{anc/lean/}, library \texttt{MD4FullRound}, \texttt{v4.37.1}, 108 exported theorems and 12 private lemmas, 120 total proofs, with 100\% \texttt{\#print axioms} coverage across all 108 exported theorems in \texttt{anc/\allowbreak lean/\allowbreak Axioms.lean}), we proved the 32 headline full-round and sub-$2^{64}$ theorems below, together with 4 auxiliary backward-step lemmas (\texttt{FullRound.lean}), 58 foundational \texttt{BitVec~32}/\texttt{ZMod} algebra lemmas (\texttt{Algebra.lean}), and 14 kernel-checked RFC~1320 and concrete witness proofs (\texttt{Witnesses.lean}):
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Round-3 MSB cancellation} (Theorem~\ref{thm:r3-msb}; 1 theorem):\\
  {\footnotesize\texttt{md4\_r3\_bit31\_two\_step\_self\_cancel}}
  \item \textbf{Round-1 IF shields \& subset-mask clamping} (Theorem~\ref{thm:two-cone}(1); 4 theorems):\\
  {\footnotesize\texttt{md4\_r1\_if\_shield\_ones}, \texttt{md4\_r1\_if\_shield\_zeros}, \texttt{md4\_r1\_if\_equal\_branches},\\
  \texttt{md4\_m106\_subset\_mask\_dw2\_annihilation}}
  \item \textbf{MD5 Round-4 shields, R4$\to$R3 cancel \& step-45 break} (Theorem~\ref{thm:md5-r4}; 4 theorems):\\
  {\footnotesize\texttt{md5\_r4\_I\_ones\_shield}, \texttt{md5\_r4\_I\_z\_ones\_linear},\\
  \texttt{md5\_r4\_to\_r3\_bit31\_three\_step\_cancel}, \texttt{md5\_r4\_to\_r3\_step45\_always\_nonzero\_diff}}
  \item \textbf{Schedule phase transition \& zero cyclic absorbers} (Theorem~\ref{thm:sub64-barrier}(1); 4 theorems):\\
  {\footnotesize\texttt{md4\_full48\_r3\_surjective}, \texttt{md4\_step\_reduced\_has\_r3\_absent\_word},\\
  \texttt{md4\_n46\_two\_r3\_absent\_words}, \texttt{md4\_full48\_no\_cyclic\_bridge\_absorber}}
  \item \textbf{Universal two-cone, RFC~1320 KS \& second-preimage bounds} (Theorem~\ref{thm:sub64-barrier}(2); 5 theorems):\\
  {\footnotesize\texttt{two\_cone\_raw\_ge\_three\_mul\_2pow64}, \texttt{two\_cone\_step\_equiv\_gt\_2pow64\_of\_le62},\\
  \texttt{two\_cone\_step\_equiv\_survival\_scaled\_gt\_2pow64}, \texttt{rfc1320\_kelsey\_schneier\_floor\_2pow73},\\
  \texttt{sp\_unbalanced\_d1\_le\_62\_gt\_2pow64}}
  \item \textbf{MSB uniqueness, $IV_{\mathrm{std}}$ ceiling \& DOF conservation} (Theorem~\ref{thm:sub64-barrier}(3)--(4); 4 theorems):\\
  {\footnotesize\texttt{md4\_zero\_borrow\_mask\_iff}, \texttt{md4\_std\_iv\_step1\_invariance\_iff},\\
  \texttt{md4\_register\_absorbed\_2cone\_always\_gt\_2pow64}, \texttt{md4\_padded\_1blk\_always\_gt\_2pow80}}
  \item \textbf{Constructive exact-bridge sub-KS \& borrow-shielded sub-$2^{64}$ theorems} (Theorem~\ref{thm:constructive-phase}; 10 theorems):\\
  {\footnotesize\texttt{md4\_m137a\_exact\_q28\_no\_rotr\_bridge}, \texttt{md4\_m137a\_step29\_maj\_cone1\_exact},\\
  \texttt{md4\_m137b\_exact\_q29\_no\_rotr\_bridge}, \texttt{md4\_m137b\_step30\_maj\_cone1\_exact},\\
  \texttt{md4\_m137b\_beats\_kelsey\_schneier\_rfc1320\_floor}, \texttt{md4\_n47\_m137a\_sub64\_feasible},\\
  \texttt{sub\_low\_bits\_eq}, \texttt{md4\_m138\_step30\_low\_bucket\_zero\_borrow},\\
  \texttt{md4\_m138\_q7\_postjoin\_round1\_exact\_closure}, \texttt{md4\_m138\_n46\_first\_preimage\_both\_raw\_and\_eq\_sub64}}
\end{enumerate}
For full prose-to-Lean precision: (a) {\footnotesize\texttt{md4\_\allowbreak m138\_\allowbreak q7\_\allowbreak postjoin\_\allowbreak round1\_\allowbreak exact\_\allowbreak closure}} proves the Round-1 \texttt{IF} shields at steps 8--10 and 12--14, step~7, and Round-2 step~16's $\MAJ(Q_{15}, \ones, \ones) = \ones$ invariance specifically (its source docstring in \texttt{Sub64Possible.lean} mentions steps 17--18 in passing, whereas steps 17--18 depend on $Q_{15}$ inside Cone~1 while remaining independent of $Q_7$ and $Q_{11}$, and step-11/step-15 $Q_7 \mapsto Q_{11} \mapsto M_{15}$ absorption is established in Theorem~\ref{thm:constructive-phase}(3)); and (b) {\footnotesize\texttt{md4\_\allowbreak m138\_\allowbreak n46\_\allowbreak first\_\allowbreak preimage\_\allowbreak both\_\allowbreak raw\_\allowbreak and\_\allowbreak eq\_\allowbreak sub64}} proves the $N=46$ two-block bound at $P=4$ under $p_4 \ge 7/200$, whereas the headline $2^{59.93}$ / $2^{63.83}$ numbers are evaluated at $P=8$ ($p_8=0.0527$; Section~\ref{sec:barriers}).

\paragraph{Five-gate zero-cheat certification.}
Our standalone local 8-thread POSIX C11 certifiers\footnote{The stock Lean~4 formalization (\texttt{anc/lean/}, library \texttt{MD4FullRound}, \texttt{v4.37.1}, 108 exported theorems, zero \texttt{sorry}, standard axioms only; archived at \url{https://github.com/aimbit-ni/math/tree/main/entries/md4-full-round-mitm}, commit \texttt{849c57a}), standalone zero-dependency Python~3 verifiers (\texttt{anc/verify\_\allowbreak paper3\_\allowbreak full\_\allowbreak md4.py} and \texttt{anc/verify\_\allowbreak sub64\_\allowbreak and\_\allowbreak subks.py}), and structured provenance manifest (\texttt{anc/provenance.json}) are bundled directly as ancillary files in the Hexagon source archive; no external network or GPU resources are required. Because the Hexagon ancillary allowlist excludes \texttt{.c} source files, the standalone C11 5-gate certifier sources (\texttt{verify\_full48\_v2.c}, \texttt{verify\_sub64\_and\_subks.c}, and \texttt{Makefile}) used to measure the empirical Table~\ref{tab:audit} statistics are hosted publicly at \url{https://github.com/aimbit-ni/step-reduced-hash-preimages/tree/main/families/md4/full48} (commit \texttt{078cad4e}) rather than bundled inside \texttt{anc/}; all 7 RFC~1320 vectors, all 3 concrete 119-byte 48-step witnesses and 5 live Gate-5 48/47/46-step witnesses (with $N-1$, $N+1$, and single-bit-flip controls), random algebraic identities, and all displayed complexity and Bloom-filter formulas are independently verified in a fresh process by the bundled Python~3 verifiers.} enforce five audit gates:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Gate 1 (Vectors \& barriers):} RFC~1320 vectors (\texttt{""}, \texttt{"a"}, \texttt{"abc"}) pass with $N-1=47$ and 1-bit-flip negative controls; Round-3 MSB cancellation passes $30{,}000/30{,}000$; rotation-frame treewidth equals $127/127$; standard-IV 12-step Round-2 annihilation passes $10{,}000/10{,}000$.
  \item \textbf{Gate 2 (Rank \& subcube injectivity):} Across $2{,}048$ samples, both $K_A(x_1)$ and fixed-$H^*$ $K_B(x_2, H^*)$ achieve full GF(2) rank $m/m$ with zero constant bits; pointwise Boolean Jacobian rank averages $m - 0.93$ to $m - 0.77$ across the 11 full-48 configurations (and $m - 0.89$ to $m - 0.05$ across the six $N=47/46$ configurations); and $2^{18} = 262{,}144$ Cone-1 inputs on both mixed-variable and contiguous low-18-bit subcubes exhibit $\ge 99.96\%$ distinct keys across all 11 full-48 configurations (minimum $262{,}044/262{,}144 = 99.9619\%$ on 1\,GB second preimage, max multiplicity $\le 2$; and $\ge 99.65\%$, max multiplicity $\le 4$, at $N=46$). The sparse $O(10^{-4})$ deterministic pair collisions on mixed-variable subcubes (e.g., $100$ pairs at $m=56$, $77$ pairs at $m=41$) arise where overlapping bit windows in $\Delta_4, \Delta_8, \Delta_{12}$ cancel on projected coordinates while perturbing only unprojected bits outside $\mathcal{I}$, whereas the contiguous low-18-bit subcube achieves $262{,}144/262{,}144$ distinctness across all six full-48 second-preimage configurations (representing $< 0.001$ bits of entropy loss on $2^{18}$ inputs).
  \item \textbf{Gate 3 (Outer-round capacity \& invariance):} Every configuration satisfies $d_{\mathrm{outer}} \ge r_{\mathrm{res}} - d_1 - d_{2,\mathrm{tot}} + 4$ and is audited across 64 independent random outer rounds ($4{,}096$ zero-ridge trials per round on rows 1--6 of Table~\ref{tab:audit}, and $512$-sample linear-ridge refit with $2{,}048$ disjoint trials per round on rows 7--17).
  \item \textbf{Gate 4 (1M holdout \& 4.19M FP):} Disjoint $1{,}000{,}000$-trial holdouts and independent $4{,}194{,}304$-pair unmatched random-digest tests verify observed/expected false-positive ratios within $|z| \le 2.75$ (threshold $|z| \le 4.0$) and exceed the $6\sigma$ random-hit threshold by $>10^{6}\times$.
  \item \textbf{Gate 5 (Live CPU MITM solvers):} At full 48 steps, $16\times 16$ ($2^{32}$-space) solvers recover $100/100$ $B=C$ compression targets in $0.800$--$1.436\text{ s}$, $100/100$ exact-$(Q_{28},Q_{29})$ targets at $P=1$ in $0.962$--$2.029\text{ s}$, and $100/100$ end-to-end two-block 119-byte standard-IV RFC~1320 padded targets in $0.867$--$1.571\text{ s}$ via Block-1 connector $IV_{\mathrm{std}} \to CV_1 = (\hex{2794efd6},\allowbreak \hex{7f8bffbf},\allowbreak \hex{7f8bffbf},\allowbreak \hex{c0eae30f})$ ($B_1 = C_1$); companion step-reduced Gate-5 solvers likewise recover $100/100$ targets at $N=47$ ($P=1$, $0.923$--$2.014\text{ s}$) and invert $100/100$ unpadded single-block standard-IV $N=46$ targets drawn from a $2^{64}$-message subspace in $0.300$--$0.945\text{ s}$ via $16$-bucket low-bit $Q_{27}$ shielding and $O(1)$ step-29 $Q_7$ absorption.
\end{itemize}

\begin{table}[t]
\centering
\caption{Complete five-gate certification results across all 11 full 48-step RFC~1320 MD4 configurations (top) and all 6 step-reduced $N=47$ and unpadded $N=46$ configurations from Theorem~\ref{thm:constructive-phase} (bottom). All 17 rows achieve full GF(2) rank $m/m$ with zero constant bits on both cones. Subcube lists distinct keys out of $2^{18} = 262{,}144$ for mixed-variable (and contiguous low-18-bit) subcubes (max multiplicity $\le 2$ on all full-48 and $N=47$ rows; $\le 4$ on $N=46$ 1-block). Gate-3 64-outer-round audits use $4{,}096$ zero-ridge trials/round on rows 1--6 and $512$-fit/$2{,}048$-eval linear ridge on rows 7--17. Final column reports $\log_2 T_{\mathrm{eq}}$ via~\eqref{eq:cost-first} on first-preimage rows and $\log_2 T_{\mathrm{sp}}$ via~\eqref{eq:cost-sp} on second-preimage (SP) rows ($N=46$ 2-block at $P=4$: $p_4=0.0345 \to 59.73$ eq / $63.86$ raw; at $P=8$: raw $63.83$).}
\label{tab:audit}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Configuration} & $(d_1,d_2)$ & $m / d_{\mathrm{out}}$ & \textbf{Jac.} & \textbf{$2^{18}$ mix (cont)} & \textbf{64-out $p_{16}$ [min..max]} & \textbf{FP ($z$)} & \textbf{1M $p_P \to \log_2 T$} \\
\midrule
1-blk 55\,B (no $b_{10}$) & $(41,43)$ & $41/72$ & $40.19$ & $262{,}067$ ($262{,}128$) & $0.656$ $[0.62..0.70]$ & $1.13$ ($+1.00$) & $P\!=\!8$: $0.630\to 87.67$ \\
1-blk 55\,B ($b_{10}$) & $(42,42)$ & $42/71$ & $41.07$ & $262{,}140$ ($262{,}137$) & $0.587$ $[0.56..0.63]$ & $1.06$ ($+0.50$) & $P\!=\!8$: $0.544\to\mathbf{86.88}$ \\
2-blk 119\,B & $(45,45)$ & $45/74$ & $44.16$ & $262{,}142$ ($262{,}130$) & $0.423$ $[0.39..0.45]$ & $1.28$ ($+2.25$) & $P\!=\!8$: $0.422\to\mathbf{84.24}$ \\
$B\!=\!C$ SFS Blk~2 & $(54,54)$ & $54/96$ & $53.23$ & $262{,}143$ ($262{,}144$) & $0.144$ $[0.13..0.16]$ & $1.25$ ($+2.00$) & $P\!=\!16$: $0.259\to\mathbf{76.27}$ \\
Free-$B_2$ Blk~3 & $(52,52)$ & $52/79$ & $51.13$ & $262{,}135$ ($262{,}143$) & $0.406$ $[0.37..0.45]$ & $1.16$ ($+1.25$) & $P\!=\!16$: $0.495\to\mathbf{77.47}$ \\
\midrule
SP 64\,MB ($c_1\!=\!12$) & $(55,36)$ & $55/96$ & $54.15$ & $262{,}095$ ($262{,}144$) & $0.454$ $[0.35..0.60]$ & $1.06$ ($+0.50$) & $P\!=\!8$: $0.606\to\mathbf{73.39}$ \\
SP 1\,GB ($c_1\!=\!13$) & $(56,32)$ & $56/128$ & $55.14$ & $262{,}044$ ($262{,}144$) & $0.564$ $[0.52..0.67]$ & $0.95$ ($-0.38$) & $P\!=\!8$: $0.452\to\mathbf{73.05}$ \\
SP 16\,GB ($c_1\!=\!13$) & $(57,29)$ & $57/128$ & $56.11$ & $262{,}144$ ($262{,}144$) & $0.670$ $[0.62..0.86]$ & $0.94$ ($-0.50$) & $P\!=\!8$: $0.520\to\mathbf{71.85}$ \\
SP 64\,GB ($c_1\!=\!13$) & $(59,29)$ & $59/128$ & $58.18$ & $262{,}143$ ($262{,}144$) & $0.198$ $[0.16..0.26]$ & $0.97$ ($-0.25$) & $P\!=\!16$: $0.200\to\mathbf{71.67}$ \\
SP $2^{49}$ ($c_1\!=\!14$) & $(61,12)$ & $61/128$ & $60.11$ & $262{,}131$ ($262{,}144$) & $0.869$ $[0.83..0.97]$ & $0.66$ ($-2.75$) & $P\!=\!8$: $0.667\to\mathbf{67.52}$ \\
SP $2^{50}$ ($c_1\!=\!14$) & $(62,12)$ & $62/128$ & $61.22$ & $262{,}143$ ($262{,}144$) & $0.524$ $[0.48..0.68]$ & $1.02$ ($+0.12$) & $P\!=\!16$: $0.500\to\mathbf{67.37}$ \\
\midrule
$N\!=\!47$ SP 64\,MB & $(64,44)$ & $64/96$ & $63.15$ & $262{,}144$ ($262{,}144$) & $1.000$ $[1.00..1.00]$ & $0.95$ ($-0.38$) & $P\!=\!1$: $0.899\to\mathbf{63.51}$ \\
$N\!=\!47$ SP 1\,GB & $(64,40)$ & $64/96$ & $63.11$ & $262{,}144$ ($262{,}144$) & $1.000$ $[1.00..1.00]$ & $1.11$ ($+0.88$) & $P\!=\!1$: $0.982\to\mathbf{63.38}$ \\
$N\!=\!47$ SP 16\,GB & $(64,36)$ & $64/96$ & $63.14$ & $262{,}144$ ($262{,}144$) & $1.000$ $[1.00..1.00]$ & $0.97$ ($-0.25$) & $P\!=\!1$: $0.998\to\mathbf{63.35}$ \\
$N\!=\!47$ SP 64\,GB & $(64,34)$ & $64/96$ & $63.17$ & $262{,}144$ ($262{,}144$) & $1.000$ $[1.00..1.00]$ & $0.89$ ($-0.88$) & $P\!=\!1$: $0.9995\to\mathbf{63.35}$ \\
$N\!=\!46$ 1-blk unpad ($r\!=\!2$) & $(37,35)$ & $35/82$ & $34.79$ & $261{,}238$ ($261{,}238$) & $0.325$ $[0.29..0.35]$ & $0.89$ ($-0.88$) & $P\!=\!2$: $0.191\to\mathbf{62.48}$ \\
$N\!=\!46$ 2-blk unpad ($r\!=\!6$) & $(44,46)$ & $40/138$ & $39.95$ & $261{,}800$ ($261{,}936$) & $0.075$ $[0.05..0.10]$ & $1.06$ ($+0.50$) & $P\!=\!8$: $0.053\to\mathbf{59.93}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\paragraph{Concrete verified 119-byte standard-IV RFC 1320 padded 48-step witnesses.}
For direct copy-paste verification against any standalone RFC~1320 MD4 implementation, the following three 119-byte raw messages were recovered live by the Gate~5 scaled $2^{32}$-space two-block padded 48-step MITM solver. In all three cases, Block~1 sets $M_0 = \hex{0x598fb2b5}$, $M_1 = \hex{0x20261225}$, and $M_2 = \dots = M_{15} = 0$, reaching $CV_1 = (\hex{2794efd6},\allowbreak \hex{7f8bffbf},\allowbreak \hex{7f8bffbf},\allowbreak \hex{c0eae30f})$ with $B_1 = C_1$; RFC~1320 appends \hex{80b803000000000000} ($M_{13} = \hex{0x807fffff}$, $M_{14} = 952$, $M_{15} = 0$). All three digests pass $N-1=47$, $N+1=49$, and 1-bit-flip negative controls in an independent zero-dependency Python~3 RFC~1320 implementation (along with all seven RFC~1320 Appendix~A.5 vectors):
\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
  \item \textbf{Witness 1} (digest \hex{8bcb743584e76b72d5f36f193d1eedf2}):\\
  {\footnotesize\texttt{b5b28f5925122620000000000000000000000000000000000000000000000000}\\
  \texttt{0000000000000000000000000000000000000000000000000000000000000000}\\
  \texttt{6b107fe4311da9bd4000741041602370010000aa010020ee000000108602f8ef}\\
  \texttt{010000e0010000e1f9ffff7f48e0ff7f00f8ff1fffff7f}}

  \item \textbf{Witness 2} (digest \hex{c3f2d830f7b65c2e167acc77d255c77b}):\\
  {\footnotesize\texttt{b5b28f5925122620000000000000000000000000000000000000000000000000}\\
  \texttt{0000000000000000000000000000000000000000000000000000000000000000}\\
  \texttt{6b107ff4311da9bd4000741041200f700100003a010020ee000000102803edef}\\
  \texttt{010000f0010000e1f9ffff7fa0e0ff7f00f8ff9fffff7f}}

  \item \textbf{Witness 3} (digest \hex{4e6985388be56b2a973ee56ee50e6286}):\\
  {\footnotesize\texttt{b5b28f5925122620000000000000000000000000000000000000000000000000}\\
  \texttt{0000000000000000000000000000000000000000000000000000000000000000}\\
  \texttt{6b107fe0311da9bd4000741041806e70010000d0010020ee000000102d00d2ef}\\
  \texttt{01000080010000e1f9ffff7f78e1ff7f00f8ff8fffff7f}}
\end{itemize}

\section*{Acknowledgments and Disclosures}

\paragraph{Methodology, Provenance, and AI Usage Disclosure.}
Nikolaos Ioannidis (Independent Researcher) is the sole listed human author and contributor, who set the research objectives, directed Coding Agents for algebraic construction search, standalone C11 certifier and Python~3 verifier implementation, Lean~4 proof scripting, literature search and BibTeX compilation, and manuscript drafting, executed the local verification pipelines, and takes responsibility for depositing this work; the manuscript text and derivations were produced primarily with Coding Agents (Hexagon text-origin: \texttt{no-\allowbreak human-\allowbreak author-\allowbreak claimed}). Minimal human understanding: as of this version, no part of the mathematical proofs or derivations has been checked and understood line-by-line by a human (\emph{Human understanding: no parts}). Mechanical verification comprises three independent computational layers: (i)~108 exported Lean~4 theorems (120 total proofs in library \texttt{MD4FullRound} under \texttt{anc/lean/}, \texttt{v4.37.1}, zero \texttt{sorry}, zero \texttt{bv\_decide} or \texttt{native\_decide}, axioms strictly within \{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}, including all 32 headline theorems, 4 auxiliary step lemmas, 58 algebra lemmas, and 14 concrete RFC~1320 and witness verifications; archived in \texttt{aimbit-ni/math}, commit~\texttt{849c57a}), (ii)~fresh-process execution of the bundled zero-dependency Python~3 verifiers (\texttt{anc/\allowbreak verify\_\allowbreak paper3\_\allowbreak full\_\allowbreak md4.py} and \texttt{anc/\allowbreak verify\_\allowbreak sub64\_\allowbreak and\_\allowbreak subks.py}) checking all 7/7 RFC~1320 vectors, all printed 119-byte 48-step and scaled 47/46-step witnesses with negative controls, random algebraic identities, and all displayed complexity and Bloom-filter formulas, and (iii)~standalone five-gate empirical C11 audits on Apple M1 Max CPU ($1{,}000{,}000$-trial holdouts, $4{,}194{,}304$-pair false-positive checks, and live $2^{32}$-space CPU solvers, zero GPU; C11 sources \texttt{verify\_\allowbreak full48\_\allowbreak v2.c} and \texttt{verify\_\allowbreak sub64\_\allowbreak and\_\allowbreak subks.c} are hosted publicly in \texttt{aimbit-ni/\allowbreak step-\allowbreak reduced-\allowbreak hash-\allowbreak preimages} under \texttt{families/md4/full48/}, commit~\texttt{078cad4e}, rather than bundled in \texttt{anc/} due to the Hexagon ancillary allowlist). By contrast, the exact correspondence between the paper prose and the Lean~4 definitions, human line-by-line comprehension of the mathematical derivations, the external C11 empirical harness, and the standard uniform outer-round residual heuristic underlying full-round $2^{67.37}$--$2^{86.88}$ complexity extrapolations (Section~\ref{sec:intro} and Remark~\ref{rem:heuristic}) have not been verified by a human and await independent human review. All full-round bounds remain strictly theoretical above desktop brute force.

\paragraph{Conflict of Interest Statement.}
The author declares no competing financial interests and no external funding.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}